\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{xcolor,fancyhdr}
\newif\ifshowchanges
\showchangesfalse % upload version: no marking
\ifshowchanges\colorlet{addedcolor}{blue!75!black}\else\colorlet{addedcolor}{black}\fi
\newcommand{\added}[1]{{\color{addedcolor}#1}}
\usepackage{tikz}
\definecolor{rust}{RGB}{151,73,28}
\definecolor{navy}{RGB}{24,61,87}
\definecolor{teal}{RGB}{9,99,102}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdftitle={Robust makespan scheduling on uniform machines without advance knowledge of job sizes},pdfauthor={David Fischer and Klaus Jansen}]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\norm}[1]{\lVert #1\rVert_1}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\OO}{O_{\eps}}
\title{\color{navy}\bfseries Robust makespan scheduling on uniform machines\\without advance knowledge of job sizes}
\author{\normalsize David Fischer\textsuperscript{1}\qquad Klaus Jansen\textsuperscript{2}\\[1.2ex]
\small\textsuperscript{1}Czech Institute of Informatics, Robotics and Cybernetics,\\
\small Czech Technical University in Prague, Czech Republic\\[.4ex]
\small\textsuperscript{2}Department of Computer Science, University of Kiel, Germany}
\date{\small 22 December 2026\\[.8ex]\added{\small\itshape Preliminary version. The proofs have not yet been independently verified.}}
\begin{document}
\maketitle
\begin{abstract}
Jobs arrive and depart one at a time on machines of arbitrary fixed speeds. We give a deterministic scheme for maintaining a nonpreemptive schedule of makespan at most \((1+\eps)\OPT\) without any advance bound on the job sizes. Migration is measured by the total work of surviving jobs reassigned to another machine. Over every prefix, this work is at most \(\beta\) times the work inserted or deleted. For \(q=1/\eps\) tending to infinity we obtain a tight bound \(2^{2^{\Theta(q\log q)}}\) on the best possible migration factor. The upper bound also covers the parameter dependence of the running time per update, with a polynomial of absolute degree in the input length. The lower bound holds even with advance knowledge of the entire sequence. A separate scheme moves at most \(O(mq)\) times the current update on each step. This is tight for \(q\) at least a sufficiently large constant times \(\log m\). The amortized algorithm combines assignments on overlapping intervals of job ranks. The lower bound propagates a change of two jobs through trees on successively slower machines. For the objective of maximizing the minimum machine completion time, the best attainable fraction under bounded amortized migration is \(1/m\) for each fixed number \(m\ge2\) of machines.
\end{abstract}

\section{Problem and results}\label{sec:intro}
The machines have positive rational speeds \(s_1\ge\cdots\ge s_m\). A job of positive rational work \(p\) takes time \(p/s_i\) on machine \(i\). Write \(w_i\) for the work assigned to \(i\). In \(Q\parallel C_{\max}\) we minimize \(\max_i w_i/s_i\). A schedule is an assignment, so the order on a machine is immaterial. We receive the speeds before the first update. Jobs arrive or depart one at a time. We start empty, and denote the offline optimum for the current jobs by \(\OPT\), with value zero on the empty set.

Let \(v_t\) be the work of the job inserted or deleted at step \(t\), and \(M_t\) the sum of the works of surviving jobs whose machine changes. We call the migration factor \(\beta\) amortized if every prefix satisfies
\begin{equation}\label{eq:mig}
             \sum_{t=1}^\tau M_t\ \le\ \beta\sum_{t=1}^\tau v_t .
\end{equation}
For an initial instance one can insert its jobs first and include their work in the budget. The stronger requirement \(M_t\le\beta v_t\) at each step is a separate question. Let \(|I_\tau|\) be the binary length of the speeds, the accuracy and the update sequence through step \(\tau\). This convention allows the use of earlier job sizes in the state. All choices of equal-cost solutions, orderings or matchings can be made deterministically, retaining old assignments as specified below.

\begin{theorem}\label{th:main}
For \(0<\eps\le1\) there is a deterministic algorithm for fully dynamic \(Q\parallel C_{\max}\) with
\[
 C_{\max}\le (1+\eps)\OPT,\qquad
 \beta\le f(1/\eps),\qquad
 \text{time per update}\ \le f(1/\eps)|I_\tau|^{O(1)}
\]
for a computable function \(f\). The algorithm needs no upper bound on the job sizes or the speed ratio. There is no additive error in the makespan.
\end{theorem}

The dependence of the migration factor on the accuracy is tight up to constants in the inner exponent. Write \(q=1/\eps\) and let \(\beta^*(q)\) be the infimum of the amortized migration factors \added{that hold for all instances, independently of the number of machines and the speeds,} of algorithms attaining this makespan guarantee, with no restriction on computation. The explicit estimate in Section~\ref{sec:params} and the lower bound in Theorem~\ref{th:lower} give, as \(q\to\infty\),
\begin{equation}\label{eq:range}
              2^{\,2^{\Omega(q\log q)}}\ \le\ \beta^*(q)
              \ \le\ f(q)\ \le\ 2^{\,2^{O(q\log q)}} .
\end{equation}
The lower bound concerns migration alone. It uses two instances of optimum one that differ in just two jobs, and remains valid when the maximum job size is known. The upper bound permits spending migration credit accumulated on earlier updates. \added{In particular, unlike the schemes of Skutella and Verschae~\cite{sv}, in which the unused reassignment potential is \(O(\eps)\OPT\) at all times, our analysis gives no bound, independent of \(m\), on the credit spent in a single update. Moreover, the time per update in Theorem~\ref{th:main} is polynomial in the length of the entire update sequence so far, and not only in the length of the current instance.}

If migration is limited separately on every update, Corollary~\ref{cor:insert} gives the same lower bound even for insertions only. For this stronger requirement Theorem~\ref{th:step} gives a simpler scheme with migration factor at most \(1000mq\) on each update. Theorem~\ref{th:stepLB} shows that this is tight, even for amortized migration, when \(q\ge c\log_2 m\) for an absolute constant \(c\). The existence of a per-update bound depending only on \(q\) remains open in this work.

For \(\smash{Q\parallel C_{\min}}\), also called machine covering, we maximize the minimum of the \(m\) completion times. In this case \(\OPT\) denotes the maximum attainable minimum.

\begin{theorem}\label{th:cover}
For each fixed \(m\ge2\) the best guaranteed fraction of \(\OPT\) for fully dynamic uniform-machine covering with bounded amortized migration is \(1/m\). The upper bound on this fraction holds even if the global maximum job size is known. The algorithm achieving \(1/m\) requires no such information, runs in polynomial time and has amortized migration factor \(O(m)\).
\end{theorem}

\begin{proof}[Impossibility of a better fraction]
Use one machine of speed one and \(m-1\) machines of speed \(d_0\in(0,1/m)\). Keep \(m\) unit jobs. One cycle inserts \(m-1\) jobs of work \(md_0\) each, then deletes them. With only the unit jobs, positive minimum completion time requires one job on every machine. With all the small jobs present, all unit jobs on the fast machine and one small job on each slow machine give minimum completion time \(m\). If at most one unit job is on the fast machine, its completion time is at most \(1+m(m-1)d_0\). For any proposed fraction \(\alpha>1/m\), choose \(d_0\) so small that this is less than \(\alpha m\). Thus at least one unit job must move to the fast machine and one back in each cycle. After \(N\) cycles the ratio in \eqref{eq:mig} is at least
\[
                        \frac{2N}{m+2Nm(m-1)d_0}.
\]
It exceeds any prescribed constant by taking \(d_0\) sufficiently small and then \(N\) sufficiently large. The global largest job has work one. For \(m=2\) just one job is inserted and deleted. The matching algorithm is given in Section~\ref{sec:cover}.
\end{proof}

\paragraph{Related work.}
Sanders, Sivadasan and Skutella~\cite{sss} used integer programming sensitivity\added{, building on the sensitivity theorem of Cook, Gerards, Schrijver and Tardos~\cite{cgst},} for insertions on identical machines. Skutella and Verschae~\cite{sv} gave schemes for arrivals and departures using amortized reassignment. \added{For makespan, the need for amortization in their schemes comes only from small jobs, and the unused reassignment potential can be kept at \(O(\eps)\OPT\). For machine covering they showed that amortization is necessary.} \added{For insertions on uniform machines, Maack~\cite{maack} combined the doubling strategy with migration and obtained competitive ratios \(8/3+\eps\) and \(4+\eps\) with \(O(1/\eps)\) amortized and non-amortized migration, respectively. Englert, Mezlaf and Westermann~\cite{emw} studied uniform machines when a bounded number of jobs may be reassigned at the end of the sequence.} Brinkop, Fischer and Jansen~\cite{bfj} gave schemes for uniform machines under a relaxed guarantee. Their general result assumes a known bound \(p_{\max}\) over the sequence and allows an additional \(O(\eps p_{\max})\) error in machine work. \added{In that scheme the reassignment potential spent per update is \(O(\eps p_{\max})\), and both the amortization and the additive error are caused only by jobs smaller than \(\eps p_{\max}\).}
Since work is divided by machine speed, this error need not be small in time on a slow machine. \added{They also give \((1+\eps)\)-competitive schemes without additive error whose migration factor depends on \(p_{\max}\) and on the number of distinct processing times.} Their full version asks about removing this relaxation. Theorems~\ref{th:main} and~\ref{th:cover} treat this question for the two objectives under the prefix guarantee \eqref{eq:mig}. Our makespan proof does not give a separate bound independent of \(m\) on how much accumulated credit is spent in one step.

\added{Robust algorithms with bounded or amortized migration have also been studied for bin packing~\cite{el09,jk13,bjk15}, for preemptive scheduling~\cite{el14}, and for machine covering on identical machines with migration factor polynomial in \(1/\eps\)~\cite{gsv}. Andrews, Goemans and Zhang~\cite{agz} and Westbrook~\cite{westbrook} studied load balancing with reassignment costs. The offline polynomial-time approximation scheme for uniform machines is due to Hochbaum and Shmoys~\cite{hs88}.}

In a recent preprint, Deppert, Fischer, Mathwieser and Verschae~\cite{dfmv} show that a single arrival can require migration factor \(2^{\Omega(1/\eps)}\) on identical machines under a per-update budget. Our lower bound uses different speeds and repeated switches so that the initial volume cannot pay for all changes. The ideas of using a tree and arguing about the assignments at its levels are inspired by their work.

For offline scheduling, Berndt, Deppert, Jansen and Rohwedder~\cite{bdjr} use an additive grid in dyadic intervals and combine jobs whose grid coefficients have equal parity. A recent preprint of Jansen~\cite{jansennew} represents grouping operations by columns of bounded \(\ell_1\) norm. In Section~\ref{sec:pairs} we use these ideas for a sensitivity bound. We compare two supplies of machine capacities and preserve entire groups of jobs on their original machines. The only offline scheduling subroutine needed in our algorithm is the published EPTAS of Jansen~\cite{jansen}. The rounding of fractional job assignments uses the slot construction of Shmoys and Tardos~\cite{st}.

\paragraph{How the algorithms use the job sizes.}
For a trial makespan \(T\), a machine of speed \(s_i\) can process \(s_iT\) work. Consider machines faster than a threshold \(u\), with total speed \(S\). At most \(\lceil S/u\rceil\) jobs can exceed \(uT\). The first \(\lceil S/u\rceil\) jobs in decreasing order have total work at most \(3ST\) when the fast set is nonempty. These statements have different uses. The first controls the size of one job left over at a cut. The second controls the sum of the work that two schedules may assign differently.

One difficulty is that jobs of size \(uT\) can occupy a whole machine just above speed \(u\). We reserve space on machines an additional factor faster. If few such machines exist, we continue both schedules past the cut and first reconcile the assignments of all comparable jobs. Only much smaller jobs can then be left over. The distance estimate for reconciling these assignments uses a grouping of jobs by pairs. Pairing equal parities permits exact addition on a coarser grid and leaves at most two unpaired jobs per level. This gives the exponent \(O(q\log q)\) in \eqref{eq:range}. A second difficulty is that a large insertion changes many ranks. Rounding work on a fixed grid lets us exchange jobs of the same rounded size, so the total change at all rank boundaries costs only a factor depending on \(\eps\) times the inserted work.

The shorter per-update algorithm uses just one cutoff. It reads jobs from largest to smallest until the earlier work exceeds \(m\lceil19/\eps\rceil\) times the current size. It can afford to replace the first assignment whenever this prefix changes. The many smaller jobs are assigned by first raising the lowest completion times with divisible work, then rounding separately in each dyadic interval. Section~\ref{sec:step} can be read independently of the amortized construction.

Section~\ref{sec:scheme} describes the algorithm and the local guarantees it uses. Sections~\ref{sec:tools}--\ref{sec:local} give the scheduling subroutines for one interval of ranks. Sections~\ref{sec:fast} and~\ref{sec:smooth} give the two ways to combine neighbouring schedules. Section~\ref{sec:finish} verifies the assignment, approximation, migration and time bounds for the whole algorithm. Section~\ref{sec:lower} proves the lower bound in \eqref{eq:range}. Section~\ref{sec:step} treats an individual migration budget for each update. Section~\ref{sec:cover} proves the matching covering guarantee.

\section{The algorithm in rank order}\label{sec:scheme}
\subsection{Rounding and fixed ranks}
Let \(b=\lceil 1000/\eps\rceil\), \(e=1/b\) and \(d=e^4\). For \(2^z\le p<2^{z+1}\) round \(p\) up to the nearest multiple of \(2^z/b\). The rounded work is at most \((1+e)p\). We use rounded work until the final calculation. We write \(T\) for the optimum of the current rounded jobs. The algorithm never has to compute \(T\). The grid has three properties that will be used repeatedly.
\begin{enumerate}
\item All sizes in \([v,Cv]\) belong to a set of at most \(b(3+\lceil\log_2 C\rceil)\) values, for \(C\ge1\). They are integer multiples of a common unit between \(v/(2b)\) and \(v/b\), allowing the smaller endpoint to be open. All larger grid sizes are multiples of this unit as well.
\item The sum of the distinct grid sizes at most \(p\) is at most \(4bp\).
\item Jobs of equal rounded size can exchange their roles. When an assignment of roles changes, retain the previous jobs in all common slots at the same machine and fill the remaining slots with the remaining jobs of the required size.
\end{enumerate}
For example, the common unit in the first assertion is \(2^{\lfloor\log_2 v\rfloor}/b\). For the second, each interval \([2^z,2^{z+1})\) contains at most \(b\) grid sizes, each below \(2^{z+1}\). Summing these upper bounds downwards from \(\lfloor\log_2 p\rfloor\) gives \(4bp\).

We can therefore measure change by the weighted symmetric difference of multisets of assignments. If \(n_{ip}\) and \(n_{ip}'\) count jobs of rounded size \(p\) on machine \(i\) before and after the change, this distance is \(\sum_{i,p}p|n_{ip}-n_{ip}'|\). The same definition applies when a table also distinguishes labels of jobs. Deleting a specified job of a given size can require exchanging it with an equal job in another role. This costs at most one extra job of the deleted size.

For \(h\ge0\), put \(u_h=s_1 b^{-h}\), \(F_h=\{i:s_i>u_h\}\), \(S_h=\sum_{i\in F_h}s_i\) and \(r_h=\lceil S_h/u_h\rceil\). We have \(S_0=r_0=0\). Let \(H\) be the first \(h\) with \(F_h=[m]\). We allow index \(H+1\) too. Ranks start at one, in nonincreasing order of rounded size. Write \(p_{(r)}=0\) beyond the end of the list, and \(W_r=\sum_{j\le r}p_{(j)}\). For \(h\ge1\),
\begin{equation}\label{eq:ranks}
 p_{(r_h+1)}\le u_h T,\qquad
 S_h/u_h\le r_h\le 2S_h/u_h,\qquad W_{r_h}\le3S_h T .
\end{equation}
Indeed, jobs larger than \(u_hT\) have to run in \(F_h\), whose total capacity is \(S_hT\). Of the first \(r_h\) jobs, those outside \(F_h\) have work at most \(r_h u_hT\). This proves the last bound. For \(h=0\) we still have \(p_{(1)}\le u_0T\).

\begin{example}
With speeds \(8,4,2,1,1\), the threshold \(u=2\) gives \(S=12\) and rank six. A seventh job of work two is possible at time one, since the seven equal jobs fit on the three fastest machines. Thus the size bound \(uT\) need not have slack. To place later jobs as extra work we use speeds above \(bu\) or make a further cut. The example uses a single threshold to illustrate the inequality.
\end{example}

\subsection{Choosing the overlaps}\label{sec:scan}
The integers \(G,K,F\ge 4\) depend only on \(e\). Section~\ref{sec:fast} fixes \(G\). Section~\ref{sec:smooth} then fixes \(K\) and \(F\), in this order. The letter \(F\) without a subscript denotes an integer. A selected overlap is a consecutive interval of ranks \((l,r]\) shared by two schedules. Along with each overlap we select one or more indices \(j\) for extra work. In their order of selection the corresponding \(S_j\)'s grow at least by a factor two. For index \(j\) reserve the machines in \(F_j\setminus F_{j'}\), where \(j'\) is the preceding selected index or zero. This group has speed at least \(S_j/2\), and every member has speed greater than \(u_j\). Reserving a group means that it will receive one additional assignment at the end. Its machines still participate in the ordinary schedules.

Scan \(h=2,\ldots,H\) in order. Keep a list of tentative indices, initially empty. Use the following rules.
\begin{enumerate}
\item If \(S_h>G S_{h-1}\), clear the tentative list. Select the overlap \((r_{h-1},r_{h+1}]\) and reserve index \(h\). Call this a \emph{large increase}. Resume at \(h+2\).
\item Otherwise, append \(h\) to the tentative list if \(S_{h-1}\ge F s_1\) and \(S_{h-1}\) is at least twice the last speed sum used. For this comparison use the last tentative \(S_{k-1}\) if there is one, and otherwise the last reserved speed sum, initially zero.
\item As soon as \(K\) tentative indices \(h_1<\cdots<h_K\) have accumulated, select the overlap \((r_{h_1},r_{h_K}]\) and reserve the indices \(h_j-1\), \(1\le j\le K\). Call this a \emph{gradual increase}. Clear the list and continue at \(h_K+1\). Discard any final incomplete list.
\end{enumerate}
No two selected overlaps share a rank. The doubling property for a large increase follows since the previously reserved speed sum is at most \(S_{h-1}\). For a gradual increase it follows from the test in step 2.

If the resulting overlaps are \((l_1,r'_1],\ldots,(l_k,r'_k]\), the windows on which we compute schedules are
\[
  (0,r'_1],\quad (l_1,r'_2],\quad \ldots,\quad(l_{k-1},r'_k],
  \quad(l_k,\infty).
\]
With no overlap the only window is \((0,\infty)\). We use \emph{window} simply for one of these rank intervals. Ignore empty ranks. The speeds and the accuracy determine all boundaries before any jobs arrive.

\begin{lemma}\label{lem:scan}
In the range of speed indices from the beginning to the end of any one window there are at most a constant number of steps \(S_h>G S_{h-1}\), counting \(S_1\) separately. Between such steps the ratio of last to first positive speed sum is bounded by a function of \(G,K,F\). This holds also for the last window, whose speed range ends at \(H\) or at its starting index if that is larger.
\end{lemma}
\begin{proof}
A window meets at most two selected overlaps, with the scan between them. A scanned large increase immediately selects an overlap, and at most one untested step is skipped after it. Thus the steps inside these two overlaps and the two ends account for at most eight exceptional steps, including the initial one. Between exceptional steps an increase is by at most \(G\). Before the threshold \(Fs_1\) is reached the ratio is at most \(FG\). Thereafter a run with no new tentative index can grow to twice the preceding comparison value and overshoot by at most \(G\) in one step. At the start of a run the comparison value is at most the current speed sum. There are at most three lists of at most \(K\) tentative indices in a window, including discarded lists. For instance \(C=(2FG)^{5K+20}\) bounds the ratio on any uninterrupted run. This deliberately loose bound also absorbs the change of index from \(h-1\) to \(h\).
\end{proof}

\subsection{Assignments and their interfaces}
For a sequence of multisets or assignment tables we call the sum of the weighted symmetric differences between consecutive tables its \emph{variation}. For numerical work vectors use the sum of the \(\ell_1\) changes. Initial creation from zero is included. We say an operation has bounded variation if on every prefix its output variation is at most a parameter-dependent constant times its input variation. All constants in the construction are independent of job sizes, machine counts and speed ratios. We use batches of changes between consecutive states, so an auxiliary procedure need only give its guarantee at the endpoints of a batch.

\begin{lemma}[Rank changes]\label{lem:rankchange}
For any fixed partition into rank intervals, the sum of the variations of their size multisets is at most \(O(b)\) times the total update work. The same holds for a bounded number of superposed partitions.
\end{lemma}
\begin{proof}
Upon insertion of work \(p\), shift the subsequent ranks by one. At the boundary following rank \(r\), the old item at \(r\) moves right. Across several consecutive boundaries inside one run of equal sizes the internal transfers cancel in the multiset differences. Thus for each distinct rounded size at most one interval gains a copy and one loses a copy, apart from the insertion itself. All these sizes are at most \(p\). Apply the geometric sum bound above. Deletion reverses the argument. If labels of subintervals are needed, apply the same proof to the partition refined at every label change.
\end{proof}

\begin{minipage}{\linewidth}
\begin{example}[Deleting the largest job]
For illustration, take a rank partition after positions two and five and rounded works \(8,4,4,2,2,2,1,1\). Deleting the job of size eight changes the three parts as follows.
\[
\begin{array}{c@{\qquad}ccc}
\toprule
\text{ranks}&1,2&3,4,5&6,7,\ldots\\
\midrule
\text{before}&8,4&4,2,2&2,1,1\\
\text{after}&4,4&2,2,2&1,1\\
\text{work distance}&12&6&2\\
\bottomrule
\end{array}
\]
The total distance is \(8+2(4+2)=20\). The maximum has halved, but the grid of the remaining jobs is unchanged. With many more copies of a tied size, that size may cross numerous boundaries. Its contribution still comes from only the two ends of its run. This example measures the input change for the window algorithms. The actual work moved between machines is analyzed in Section~\ref{sec:finish}.
\end{example}
\end{minipage}

We compute one schedule for each window. For later use, label jobs within a window by its intersections with the overlaps and with the \(K-1\) intervening rank intervals of each gradual increase. When a label changes, treat this as a deletion and insertion. The same convention applies to all later partitions into ranks.

Here is how to keep labels when a schedule specifies only counts of each size. For one size, make a table whose rows are labels and whose columns are machines. The new row and column sums are prescribed. Delete entries in the old table until no row exceeds its new sum, then do the same for columns. Each unit deleted is charged to a decrease of a row or column sum. Fill the missing units by pairing rows and columns with positive residual demand. This is possible since the two residual totals agree. The number of additions is at most the number deleted plus the absolute change of the total. Multiplying by the job size and summing bounds the table variation by a constant times the variations of the two margins. The same proof works with a column for unassigned jobs or with assignment roles in place of machines.

\begin{proposition}[Window schedules]\label{prop:windows}
Each window admits a schedule on the original machines of makespan at most \((1+e)T\) with bounded variation in its input. The time bound has the form in Theorem~\ref{th:main}.
\end{proposition}
The proof is in Section~\ref{sec:local}. The following description specifies the interface between consecutive window schedules. Let \(A\) and \(B\) be the left and right schedules. On machine \(i\), let \(P_i\) be the work in \(A\) before the overlap, \(X_i\) its work in the overlap and \(Y_i\) the work in \(B\) in the overlap. Write \(A_i,B_i\) for the full loads in work units. Thus \(A_i=P_i+X_i\), and \(B_i\ge Y_i\). Put \(L_i=\max(A_i,B_i)\). We construct a partial assignment of the overlap, with work \(R_i\) on machine \(i\). Define
\begin{equation}\label{eq:D}
       D_i=(P_i+R_i-Y_i)_+,\qquad z_+=\max(0,z).
\end{equation}
The number \(D_i\) bounds the excess work relative to the beginning of \(B\) when the left part and the partial assignment replace that beginning. Figure~\ref{fig:join} shows this comparison for a single overlap.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[->,navy] (0,0) -- (11.4,0) node[above left] {increasing rank};
\draw[teal,densely dashed] (3.4,.05) -- (3.4,-3.15);
\draw[teal,densely dashed] (7.4,.05) -- (7.4,-3.15);
\node[above,teal] at (3.4,0) {\(l\)};
\node[above,teal] at (7.4,0) {\(r'\)};
\foreach \x/\y/\w in {0/-.88/3.4,7.4/-1.86/3.6,0/-2.98/3.4,7.4/-2.98/3.6}{
 \path[draw=navy!75,fill=navy!7] (\x,\y) rectangle ++(\w,.6);
}
\foreach \y in {-.88,-1.86,-2.98}{
 \path[draw=teal,fill=teal!11] (3.4,\y) rectangle ++(4,.6);
}
\node[anchor=east,navy] at (-.14,-.58) {left window};
\node[anchor=east,navy] at (-.14,-1.56) {right window};
\node[anchor=east,navy] at (-.14,-2.68) {joined list};
\node at (1.7,-.58) {\(P_i\)};
\node at (5.4,-.58) {\(X_i\)};
\node at (5.4,-1.56) {\(Y_i\)};
\node at (9.2,-1.56) {\(B_i-Y_i\)};
\node at (1.7,-2.68) {\(P_i\)};
\node at (5.4,-2.68) {\(R_i\)};
\node at (9.2,-2.68) {\(B_i-Y_i\)};
\draw[->,teal,semithick] (5.4,-3.04) -- (5.4,-3.52);
\node[below,teal] at (5.4,-3.52) {unassigned overlap jobs go to reserved machines};
\end{tikzpicture}
\caption{A single join viewed on machine \(i\). Column widths show rank intervals, independently of work. Both windows contain the jobs in \((l,r']\). We replace their two assignments by one partial assignment. At the right boundary the new cumulative work is \(P_i+R_i\), and the right window originally had \(Y_i\). Their positive difference is \(D_i\).}
\label{fig:join}
\end{figure}

\begin{proposition}[Combining two windows]\label{prop:seam}
Let \(j_*\) be the last reserved index of the overlap. The partial assignment and its unassigned jobs have bounded variation in the two schedules and their input labels, together with the rank sample specified below. They satisfy
\begin{equation}\label{eq:seam}
 P_i+R_i\le (1+3e)L_i,\qquad
 \sum_i D_i\le d S_{j_*}T .
\end{equation}
Each unassigned job is directed to a reserved index \(j\) of this overlap. For each such \(j\) the directed work is at most \(d S_j T\) and each job has size at most \(e u_jT\).
\end{proposition}

For an overlap beginning after rank \(r_a\) we also observe the sample of ranks \((\lfloor r_a/2\rfloor,r_a]\). Its work is \(V\). Then
\begin{equation}\label{eq:sample}
 p_{(r_a+1)}\le 2V/r_a,\qquad V\le 3S_a T .
\end{equation}
The first inequality includes zero padding beyond the end. The samples have bounded total variation by Lemma~\ref{lem:rankchange}, since \(r_{a+1}\ge b r_a/2\).

\paragraph{Completing an update.}
Keep the partial assignments on overlaps and the unique window assignment elsewhere. On each machine read this tentative assignment in decreasing order of size, with rank intervals resolving ties. Keep a prefix, using a threshold between \((1+4e)\max_A A_i\) and \((1+5e)\max_A A_i\), where the maximum ranges over all window schedules. Stop at the first job that would exceed the threshold. Give each rejected job to the last reserved index of the last overlap completed before its rank. Section~\ref{sec:finish} proves that this index exists and that the extra work is small. Put these jobs and those directed by Proposition~\ref{prop:seam} on the reserved groups, using the balancing procedure below. This specifies the whole algorithm once the three local operations have been justified.

\section{Tools for controlling changes}\label{sec:tools}
\subsection{Thresholds, prefixes and small jobs}
When a nonnegative reference \(x\) changes, a threshold in \([c x,c' x]\), \(0<c<c'\), will always be implemented as follows. Keep the old value if possible. Otherwise reset it to \((c+c')x/2\). The sum of the reference values at resets is at most a constant depending on \(c,c'\) times the variation of \(x\). Indeed, two successive reset values of \(x\) differ by at least a fixed fraction of the larger one. This reasoning bounds the sum of the old values at resets too, since an old value is at most the new one plus the absolute change during that update. We use the same argument for epochs. With initial work \(W_0>0\), end an epoch when the accumulated input variation reaches \(\theta W_0\) for a fixed \(0<\theta<1\). At the next state we may reconstruct an assignment costing \(O(W_0+\text{accumulated variation})\). This is bounded by a constant times the changes since the last reconstruction. If \(W_0=0\), start anew at the first positive input.

\begin{lemma}[Keeping a prefix]\label{lem:prefix}
On one machine let a tentative list of jobs be ordered by decreasing size, with a fixed priority among ties. Assume its total work is at most \(C x\) for some changing \(x\). Keeping the longest prefix up to a threshold in \([cx,c'x]\) as above has bounded variation in the list and \(x\). This is also true if the list is longer and only the retained work is bounded by \(c'x\).
\end{lemma}
\begin{proof}
A reset permits replacing both old and new prefixes, since their works are bounded by \(c'\) times the respective references. The sum of these costs is bounded by the reset argument and the one-step changes of \(x\). With a fixed threshold and jobs ordered by decreasing size, insert one job of size \(p\). If it affects the prefix, the old retained jobs lost form a suffix of work at most \(2p\). Indeed, at most \(p\) additional space is needed, and the last job removed has size at most \(p\). If the new job is itself the first that fails, the previous suffix had work less than \(p\). Deletions reverse this argument. Apply deletions before insertions for a batch. We use only priorities in decreasing size order with a fixed order of tied labels.
\end{proof}

\begin{lemma}[Balancing additional jobs]\label{lem:balance}
Suppose machine \(i\) of speed \(s_i\) already carries prescribed work \(a_i\ge0\). There is a bounded-variation assignment of a changing set of additional jobs, of maximum size \(p^*\) (zero for the empty set), with
\[
  \frac{w_i}{s_i}\ \le\
  \max\left\{\frac{a_i}{s_i},(1+\lambda)
  \frac{\sum_i a_i+\sum_{\rm additional}p}{\sum_i s_i}\right\}
       +\frac{2p^*}{s_i}
\]
for each \(i\) and fixed \(0<\lambda<1\). Changes in the prescribed work are charged in \(\ell_1\).
\end{lemma}
\begin{proof}
Keep a threshold \(U\) between the displayed average and \(1+\lambda\) times that average. If it is reset, reassign all additional jobs greedily. Otherwise remove departing jobs and update the prescribed work. On a machine with at least three additional jobs, as long as its work excluding its two largest additional jobs exceeds \(s_i U\), remove a smallest additional job. When fewer than three remain, stop there. Insert removed jobs and arrivals one at a time on any machine with current work at most \(s_i U\). Such a machine exists by the average bound including all pending jobs. Each insertion restores the bound excluding the two largest jobs. This proves the claimed load estimate.

Let \(z_i\) be the largest additional job currently on \(i\), with zero used for an empty set. While \(U\) is fixed use the potential
\[
                 \sum_i (w_i-z_i-s_iU)_+ .
\]
Deleting an additional job cannot increase the potential, since the decrease of \(z_i\) is at most the deleted work. Greedy insertion leaves the corresponding summand zero. Removing a smallest job of work \(p\) under the stated test decreases the potential by \(p\), since the former summand exceeds the second largest additional size. Prescribed changes increase it by at most their absolute sum. At a reset the new potential is at most the total work and the greedy reassignment costs at most this much. Charging resets as above completes the proof.
\end{proof}

\subsection{Integer programs of fixed local dimension}\label{sec:ip}
\added{We give a self-contained sensitivity argument. It is in the spirit of the proximity theorem of Cook et al.~\cite{cgst} and of the Graver-basis techniques for \(n\)-fold integer programs~\cite{hor13,ew20}.} It also supplies a running-time bound without requiring a bound on the number of machines in an integer program. Consider blocks \(x_i\) of bounded dimension, integer variables, a fixed number of equations \(B_i x_i=b_i\) per block, and a fixed number of common equations \(\sum_i A_i x_i=b_0\). The matrices have integer entries of absolute value at most a parameter \(\Delta\). Coefficients and dimensions may depend on the accuracy. All variables have integer bounds. For a fixed-dimensional program one block suffices.

\begin{lemma}\label{lem:sens}
For a fixed matrix and fixed linear objective, suppose both sets of right-hand sides and bounds are feasible and admit optima. Given an old optimum there is a new optimum at \(\ell_1\) distance at most
\[
          g\bigl(\norm{\Delta b}+\norm{\Delta l}+\norm{\Delta u}\bigr),
\]
where \(l,u\) are the variable bounds, and \(g\) depends only on the indicated parameters. Here \(\Delta b,\Delta l,\Delta u\) denote changes. A closest new optimum can be found in parameter-dependent time times a polynomial of absolute degree in the input length when variable magnitudes are bounded by a parameter times a polynomial of absolute degree in that length.
\end{lemma}
\begin{proof}
We first record an elementary bound. In dimension \(t\), a nonempty multiset of integer vectors of norm at most \(D\) in \(\ell_\infty\), with sum zero and no proper nonempty zero submultiset, has at most
\[
            \mathcal B(t,D)=(2D+1)^t(t+1)t!\max(1,D)^t
\]
members. To see this, group equal vectors as columns of \(M\). In the cone \(Mz=0,\ z\ge0\), a nonzero vector of minimal support spans a ray on that support. Otherwise a null vector linearly independent of it would allow movement until a positive coordinate vanished. The primitive nonnegative integer generator has at most \(t+1\) nonzero entries, each at most \(t!\max(1,D)^t\) by minors. From the given multiplicity vector repeatedly subtract the largest nonnegative real multiple of such a generator supported on the remaining coordinates. Each subtraction removes at least one coordinate. If any multiplier is at least one, the original vector contains that integer generator and so, by minimality, equals it. Otherwise there are at most \((2D+1)^t\) multiples of size less than one. This proves the bound, including a zero column.

Write a vector in the integer kernel as signed unit moves. In each block partition the moves into minimal nonempty sets whose local images sum to zero. Their sizes are bounded by \(\mathcal B(t,\Delta)\), where \(t\) bounds the local row count. The common images of these sets have entries bounded by \(\Delta \mathcal B(t,\Delta)\). Partition once more by the common rows. Thus the original vector is a sum of integer kernel vectors of norm bounded by
\[
      g_0=\mathcal B(t,\Delta)\mathcal B(r,\Delta \mathcal B(t,\Delta)),
\]
where \(r\) is the common row count. Every summand is conformal, meaning that all nonzero moves in any coordinate have the sign of the original difference.

For sensitivity, take the difference between a closest new optimum and the old one. Include signed artificial unit columns for changes of the right-hand sides, so the difference augmented by these units has zero image. Artificial columns for common rows may be placed in a separate block. Mark all artificial moves and, in each variable, mark the number of moves needed to make both of the following operations safe for an unmarked summand \(v\). We want to add \(v\) at the old solution and subtract it at the new one. For an increasing coordinate from \(x\) to \(y\), mark at most \((y-u_{\rm old})_++(l_{\rm new}-x)_+\) units, using all units if necessary. For a decreasing coordinate use \((l_{\rm old}-y)_++(x-u_{\rm new})_+\). The number is bounded by the absolute changes of the two bounds. By conformality a summand containing no mark is feasible in both directions. Its objective change must be zero by the two optimalities, contradicting minimum distance. Each summand therefore contains a mark. This proves the claim with \(g=g_0\) for the augmented dimensions.

For computation, from any feasible solution search for a strictly improving integer kernel move of norm at most \(g_0\). List the bounded moves in each block, retaining only those that satisfy the local equations homogeneously and respect the current bounds. A dynamic program over blocks keeps the common image and total norm used, storing a best cost and a predecessor for each pair. The number of states is bounded by \((2g_0\Delta+1)^r(g_0+1)\). A strictly better solution would give an improving move by the decomposition. Moreover, a best move closes at least a \(1/L\) fraction of the gap if \(L\ge1\) bounds the distance to an optimum. Here \(L\) can be the sum of variable ranges. After integer scaling, a polynomial number of iterations in \(L\) and the objective bit length suffices. For feasibility start at the lower bounds, adding positive and negative artificial variables for every row and minimizing their sum. Their necessary ranges are bounded by the row discrepancies and the sum of the original ranges times \(\Delta\). To break objective ties by distance, use a secondary separable absolute-value cost. The same dynamic program evaluates the cost change of a block move. For a conformal sum the sum of the individual changes from the initial point is at most the total change, by convexity in each coordinate. This gives the same improvement bound. Equivalently, two linear pieces per coordinate suffice. All these steps have the asserted time bound.
\end{proof}

\paragraph{A useful application.}
Suppose a multiset of jobs of sizes in \([v,Cv]\) has two assignments \(X,Y\) to the same machines. On each machine we must leave room for fixed work \(P_i\) coming from larger jobs. In the following formulas \(X_i,Y_i\) denote the two work totals. Choose a new assignment \(Z\) of exactly these jobs with
\begin{equation}\label{eq:adjust}
              Z_i\le \max(X_i,Y_i-P_i).
\end{equation}
Among these assignments minimize the sum of absolute differences from the counts of \(Y\) on each machine and for each size. The assignment \(X\) is feasible. In the common grid unit this is a program of Lemma~\ref{lem:sens}. There is one common count equation per size. A local load equation has a nonnegative slack. Local equations with two nonnegative difference variables express distance from \(Y\). The constraint matrix and the linear cost on differences are fixed. Counts of equal-size jobs are matched on their previous machines whenever possible.

For fixed \(v,C\) this program has bounded variation if the preceding jobs have size at least \(v\). Count changes cost at least \(v\). All jobs in the range and the preceding jobs are multiples of a common grid unit in \([v/(2b),v/b]\). Changes to the right-hand sides in these units are bounded by the changes in the three input tables divided by that unit. Use Lemma~\ref{lem:sens} and convert a count difference back into work at cost at most \(Cv\). The same proof applies to a relaxed bound
\begin{equation}\label{eq:relax}
                  Z_i\le (1+e/4)\max(X_i,Y_i-P_i).
\end{equation}
Round the right-hand side down to whole grid units. Since the unscaled maximum is an integer in these units, a change by one unit changes its rounded multiple by at most two.

For the sensitivity proof, harmless upper bounds on slack and count variables can be taken common to the two instances being compared. For computation a capacity above the work of all jobs can be truncated to that work. Equivalently one may leave the slack unbounded above in the sensitivity argument, since only finite differences of solutions occur. If both assignments of the jobs in the range are empty, use the empty answer irrespective of \(P\). At a transition with one empty endpoint the entire changed multiset of jobs in the range is charged directly to the input.

\subsection{A sharper distance bound by pairing jobs}\label{sec:pairs}
The previous argument controls the change when the input changes. We also need to bound the distance of the answer from \(Y\) in a \emph{single} instance. This second bound will determine the threshold for a large increase in cumulative speed. A direct application of Lemma~\ref{lem:sens} would lose a logarithmic factor in the final exponent.

\begin{lemma}\label{lem:pairs}
Let \(C_0=20b^2\) and let the jobs in both assignments have grid sizes in \([v,C_0v]\). Assume that every positive \(P_i\) is at least \(v\). A minimum count-distance assignment \(Z\) under \eqref{eq:relax} satisfies
\begin{equation}\label{eq:dist}
       \sum_{i,p}p\,|Z_{ip}-Y_{ip}|\le g_{C_0}\sum_iP_i ,
         \qquad g_{C_0}=2^{O(b\log b)} .
\end{equation}
Here \(Z_{ip}\) denotes the number of jobs of size \(p\) on machine \(i\), and similarly for \(Y\).
\end{lemma}
\begin{proof}
Put \(c_i^0=\max(X_i,Y_i)\) and \(c_i^1=\max(X_i,Y_i-P_i)\). The old capacities accommodate \(Y\), the new ones accommodate \(X\), and \(0\le c_i^0-c_i^1\le P_i\). We shall construct a witness close to \(Y\) for the new capacities multiplied by \(1+e/4\). The algorithm still uses the count minimizer in \eqref{eq:relax}.

\paragraph{Splitting large capacities.}
Write \(M=C_0v,\ a=64b,\ W=aM\). For any capacity \(c\) make \(\lfloor c/W\rfloor\) bins of capacity \(W+M\) and one bin of capacity \(c-W\lfloor c/W\rfloor\), omitting the latter when its capacity is below \(v\). An assignment of work at most \(c\) splits among these bins. Fill successive large bins until reaching work \(W\) or running out of jobs. The overshoot is at most \(M\), and the remainder fits. The sum of the bin capacities is at most \((1+1/a)c\).

Match identical bins on the same machine before and after the change. Let \(d_0\) be the total number of unmatched bins, counting both sides. A machine with no capacity change contributes zero. Otherwise it contributes at most \(3+(c_i^0-c_i^1)/W\), including the two possible remainders. Thus \(d_0\le4\sum_iP_i/v\).

\paragraph{A description by a small number of integer equations.}
The next construction describes how the jobs in a bin are grouped. An object of a specified kind and size will be called a token. Each job supplies one token. A rule consumes some tokens and can produce one new token. For every token type use one equation saying that consumption minus production equals the external supply of this type. The variables are the nonnegative integer numbers of uses of the different rules. External supplies consist of the jobs and one token per bin, with its capacity rounded as below. The rules are as follows.

Use levels \(j=\lfloor\log_2 v\rfloor,\ldots,\lfloor\log_2(W+M)\rfloor\) and units \(\delta_j=2^j/a\).
\begin{enumerate}
\item An exact token at level \(j\) represents work \(u\in[2^j,2^{j+1})\) that is a multiple of \(\delta_j\). Jobs directly supply such tokens by the original grid. Two exact tokens of this level whose integer coefficients \(u/\delta_j\) have the same parity may be replaced by one exact token at level \(j+1\) of their sum, if that level exists. Indeed \(\delta_{j+1}=2\delta_j\).
\item A partial sum at level \(j\) has value a positive multiple of \(\delta_j\) at most \(9\cdot 2^j\). To form it, use at most two exact tokens of level \(j\) and optionally one partial sum of level \(j-1\). Require at least one input. Round the sum up to a multiple of \(\delta_j\). Allow only the indicated output range.
\item A bin of capacity \(c'\) has level \(j=\lfloor\log_2 c'\rfloor\) and label \(u=\delta_j\lceil c'/\delta_j\rceil\). Its token can be consumed alone for an empty bin, or together with one partial sum of any level of value at most \((1+2/a)u\).
\end{enumerate}
Every rule has a column of \(\ell_1\) norm at most four. The number of rows is at most
\[
          r=15a\bigl(2+\lceil\log_2((a+1)C_0)\rceil\bigr)=O(b\log b).
\]

Any assignment within the bin capacities can be encoded. For one bin process exact tokens upwards, pairing same-parity coefficients while possible. There remain at most two unpaired tokens per level. No merge can be required past the top level, since an exact sum never exceeds the total work in the bin. Add the unpaired tokens to a running partial sum from the lowest occupied level to the highest occupied level, including intervening empty levels. At level \(j\) their exact cumulative work is less than \(4\sum_{t\le j}2^t=8\cdot2^j\) and the accumulated rounding is less than \(2\delta_j\). This verifies the range in rule 2. At the final occupied level \(j\) the bin contains at least \(2^j\) work. Thus rounding adds at most a \(2/a\) fraction, as required in rule 3. Exact pairing is important here. Rounding every pair separately could introduce error at every level on the same work.

Conversely, any nonnegative integral solution of the equations is realizable. Process the rules in increasing level order, forming exact tokens before partial sums, and consume the bin tokens last. The equations provide exactly the required inputs, since every produced token is used only later. The rules join objects without splitting them. They therefore give a collection of trees, one per bin, whose leaves other than bin tokens are precisely the jobs. Any partial sum bounds its true work from above. Matching bin tokens to bins of the same label gives total work on machine \(i\) at most
\[
                (1+1/a)^2(1+2/a)c_i^1\le(1+e/4)c_i^1
\]
for the new bin supply. The two factors \(1+1/a\) account for splitting capacities and rounding bin labels. A single bin receives at most \(2(W+M)\) work.

\paragraph{Changing few rules.}
Use the encoding of \(Y\) with the old bins. For the new bins an integral solution exists by encoding \(X\). The external supply changes only in the bin counts and by at most \(d_0\) units in \(\ell_1\). In the zero-sum argument of Lemma~\ref{lem:sens}, a sharper bound for columns of \(\ell_1\) norm at most four is
\[
                         L_0=(2r+1)^4(r+1)4^r .
\]
Indeed, there are at most \((2r+1)^4\) different signed integer columns, by writing each as a sum of four signed unit vectors or zeros. Every minor has absolute determinant at most \(4^r\) by Hadamard's inequality. Apply the same nonnegative ray argument, including the signed unit columns for the supply changes. With zero objective and unchanged nonnegativity bounds, a closest integral solution for the new bins differs in at most \(L_0d_0\) rule occurrences, counting deletions and additions. Equivalently, every conformal zero-sum piece of the augmented difference must contain a changed supply unit.

\paragraph{From rule changes to actual migration.}
For each rule with old count \(u\) and new count \(u'<u\), mark \(u-u'\) of its occurrences in the old trees. Keep every old tree whose bin is matched on its machine and which has no mark. The remaining rule counts, after subtracting these whole trees from the new solution, are nonnegative. They satisfy the equations for precisely the remaining job and bin supplies. Hence they can be realized by the same ordering of rules. This preserves all jobs of every kept tree on their original machines.

At most \(L_0d_0\) matched pairs of bins have lost a tree. The number of old and new bins outside the kept trees together is at most \((2L_0+1)d_0\). Their combined work is at most \(2(W+M)(2L_0+1)d_0\). Passing from this witness to a minimum count-distance assignment costs a factor at most \(C_0\) in work. This proves \eqref{eq:dist}, for example with
\[
                 g_{C_0}=32(L_0+1)(a+1)C_0^2 .
\]
\end{proof}

\section{Scheduling with a prescribed load on one machine}\label{sec:bounded}
The window algorithm sometimes replaces several fast machines by one machine of speed \(P\), called the pool. Work \(b_0\ge0\) is already prescribed on it. If the pool is absent set \(P=b_0=0\). Other machines will be called ordinary. The input variation includes changes in \(b_0\). In this section \(U\) denotes any comparison time witnessing feasibility of the current instance, including the prescribed work. Extra bounds on individual jobs, when used, are stated explicitly. They are required only for this comparison time. No algorithm is given \(U\).

\subsection{A pool of substantial speed}\label{sec:dominant}
\begin{lemma}\label{lem:dominant}
If the sum \(S\) of all speeds, including \(P>0\), is at most \(C P\), then for every fixed \(C\) and \(\rho>0\) a bounded-variation schedule of makespan at most \((1+\rho)U\) can be maintained. The update time is \(f(C,1/\rho)|I_\tau|^{O(1)}\).
\end{lemma}
\begin{proof}
Assume \(0<\rho<1\). Use epochs as above with \(W_0\) equal to initial total work including \(b_0\), and \(\theta=\rho/(100C)\). Write \(b_0^0\) for the initial prescribed work. At a positive epoch start, for a trial time \(t\) give the pool available capacity
\[
                        P t-b_0^0+2\theta W_0 .
\]
Skip a negative capacity and omit a zero-capacity machine. Use capacities \(s_i t\) for the ordinary machines. Run the offline EPTAS of Jansen~\cite{jansen} with these capacities as speeds, ignoring the initial prescribed work since it has already been deducted. Accept a trial if the returned makespan is at most \(1+\rho/10\). Feasibility at time one guarantees acceptance. A call has positive rational speeds after deleting zero capacities, independent indivisible jobs and no additional restrictions. Scaling works by a common denominator, with a corresponding scaling of speeds, is permissible. An empty job set needs no call.

Use the first accepted geometric trial, starting at \((1-\theta)W_0/S\), with ratio \(1+\rho/10\), ending at the first trial at least \(W_0/P\). At the upper endpoint putting every initial job in the pool is possible. At any later state in this epoch, a feasible schedule at \(U\) gives a placement of the initial jobs at trial \(U\). Delete intervening arrivals, restore departed initial jobs to the pool and account for the difference of the prescribed works. These two extra requirements together are at most \(2\theta W_0\). Also \(U\ge(1-\theta)W_0/S\). Hence the stored \(t\) is at most \((1+\rho/10)U\) throughout the epoch, regardless of which jobs depart.

Keep surviving initial jobs in place and assign all arrivals to the pool. The ordinary completion times are at most \((1+\rho/10)t\). The pool's total work is at most
\[
 b_0^0+2\theta W_0+(1+\rho/10)(Pt-b_0^0+2\theta W_0)
 \le (1+\rho/10)Pt+5\theta W_0.
\]
Use \(W_0/P\le CU/(1-\theta)\) to obtain the stated ratio. The epoch argument bounds migration, and the number of trials depends only on \(C,\rho\).
\end{proof}

\subsection{A bounded range of ordinary speeds}
The next lemma allows an arbitrary number of machines at any of the ordinary speeds. This is important when a large number of equal-speed machines enter a window together.

\begin{lemma}\label{lem:bounded}
Suppose, after a common normalization, the ordinary speeds are in \([1,R]\), an optional pool has \(P\ge1\) if present, and every job has \(p\le R U\). There is a bounded-variation schedule of makespan at most \((1+\rho)U\) in time \(f(R,1/\rho,b)|I_\tau|^{O(1)}\). Here and below a common normalization may divide all speeds and multiply the comparison time by the same number, leaving the job grid unchanged.
\end{lemma}
\begin{proof}
We first round ordinary speeds up to powers of \(1+\rho/10\), for \(0<\rho\le1\). Feasibility at \(U\) is preserved. Returning to the original speeds costs this factor at the end. Increase \(R\) to an integer at least two bounding the rounded speeds and the former \(R\). Write \(k\) for the number of distinct rounded ordinary speeds, bounded in terms of \(R,\rho\). Set \(\lambda=\rho/(1000(k+1))\). We give a recursion on the number of remaining distinct ordinary speeds. All levels use the same grid, \(R\) and \(\lambda\).

\paragraph{Additional option in the recursion.}
We may have an unlimited supply of machines of one speed \(s_f\in[1,R]\), each receiving at most one job. We call this the fallback option. It is absent at the root. When it is present let \(S\) be the total finite speed, including the pool. If \(S=0\) all jobs use this option. Otherwise keep only the first \(N=\lfloor S/s_f\rfloor\) jobs active. Every later job can use the fallback option, because more than \(N\) jobs exceeding \(s_f U\) would have to run on finite machines of total capacity \(SU\). This rank operation has bounded variation. During the rest of the proof \(W\) counts the active work and \(b_0\). With the option, at most \(Ns_fU\) active work is on fallback machines in a comparison assignment. Thus \(W\le2SU\), a bound also valid without the option. The references to active jobs below include all jobs if there is no fallback option.

Write \(M\) for the sum of ordinary speeds, so \(S=M+P\). If \(P>0\) and \(P\ge M\), use Lemma~\ref{lem:dominant} with accuracy \(\lambda\). If the fallback option is present, add \(N\) machines of its speed. The new total speed is at most \(4P\). Split any jobs placed together on such a machine among free fallback machines. There are enough since there are at most \(N\) active jobs. Machines beyond the number of present jobs need not be materialized. In this application with \(P\) large in binary one can also cap \(N\) at the number of active jobs at the start of the epoch in Lemma~\ref{lem:dominant}, since all subsequent arrivals in that epoch go to the pool. Use the original total speed in the starting lower bound on the trial time. The comparison for the initial jobs requires at most one fallback machine per initial job. If \(P=M=0\), the fallback case is trivial and without fallback only the empty instance is feasible.

\paragraph{An epoch and three ranges of work.}
It remains to consider \(P<M\). There are \(m'\ge1\) ordinary machines. Start an epoch with \(a=W_0/S>0\) and restart after variation \(W_0/4\). Throughout it,
\[
                 \tfrac34 aS\le W\le\tfrac54 aS,\qquad a\le3U .
\]
Choose constants \(\mu=\lambda\), \(J=\lceil 8R(k+1)\rceil\) and \(L=\lceil 2RJ/\lambda\rceil\). We shall construct two assignments. The first is for jobs with \(\mu a\le p\le La\). The second is for jobs with \(p\ge Ja\). They overlap on \([Ja,La]\). Jobs below \(\mu a\) will be assigned last. Both assignments include the prescribed work on the pool in their makespan comparisons, but it is counted only once when they are combined.

The reason for the overlap is that a very large job can force us to move some jobs in the first assignment. When such a job exceeds \(La\), jobs below \(Ja\) are small enough to be reassigned greedily. The integer program in \eqref{eq:adjust} ensures that only these small jobs can be displaced.

\paragraph{First assignment.}
We describe a fixed-dimensional configuration program and why its matrix stays fixed during the epoch. For each job in the first range round its work up locally to a multiple of \(h=\mu\lambda a\). This changes the size by a factor at most \(1+\lambda\). Keep the original grid size as its type, so the two assignments can later use the same jobs. The number of types is bounded in terms of \(R,k,b,\lambda\).

If \(P>0\), let \(Q=R/\lambda\). For \(P\ge Q\) split the pool into \(\lfloor P/Q\rfloor\) equal-speed copies, with speed in \([Q,2Q]\). For \(P<Q\) use the pool itself. Represent its prescribed work by artificial jobs of work \(h\) allowed only on these copies. Use their total \(b'\) with
\[
    0\le \min(b_0,(L+6)aP)-b'\le 2h .
\]
Write \(w=\min(b_0,(L+6)aP)\). Keep the old multiple while possible. On a reset round \(\max(0,w-h)\) to a nearest nonnegative multiple of \(h\). At zero and in the interval below \(h\) use zero when a reset is needed. After a nonzero reset a change of at least \(h/2\) is needed before the next reset. After a reset to zero, \(w\le 3h/2\), and reaching \(w>2h\) requires a change of at least \(h/2\). Hence the variation of the artificial work is bounded by a constant times the variation of \(b_0\), including initialization and the epoch charge. When \(P=0\) there are no copies or artificial jobs.

Use all configurations of work at most \((2L+20)a\) times the speed of the machine. A configuration records the number of jobs of each type on one machine. For the fallback option use one position per job of the first range with a singleton or empty configuration. These positions are interchangeable. The variables count machines using each configuration at each speed, distinguishing the pool copies from ordinary machines. Equations count the machines of each kind and the required jobs of each type. Choose a lexicographic minimum of the numbers of machines at each possible completion time, in descending order of that time. A fixed linear objective during the epoch implements this order. The number of jobs in the first range is at most \(2S/\mu\) and \(S<2m'R\), so a fixed integer base larger than the maximum number of machines and positions in the epoch suffices.

Here are two bounds on the optimal value of the largest completion time. On ordinary machines alone, greedy placement of the rounded real jobs has completion time at most \(4a+(1+\lambda)La\), using \(W\le5aS/4\), \(S<2M\), and minimum speed one. Balancing the artificial jobs separately gives at most \((L+6)a+h\) on the pool copies. Thus the configuration limit is sufficient. For the second bound use a comparison schedule at \(U\), discarding other real jobs and reducing the baseline to \(b'\). The rounded work on each machine fits within \((1+\lambda)U\). If split, the pool can distribute its work among the copies with an extra time at most \((1+\lambda)RU/Q\), by greedy placement. The artificial jobs satisfy the same size bound as the real jobs since \(h\le 3\mu\lambda U\). Consequently the minimum makespan in the program is bounded by both \((2L+20)a\) and \((1+3\lambda)U\). This follows by using the better of the two comparison assignments, even if the second alone exceeds the enumeration limit.

Use the original grid works again and combine the pool copies. If \(b_0\le (L+6)aP\), restoring the actual baseline adds at most \(2h/P\) on the pool. If \(b_0>(L+6)aP\), the first comparison above has maximum at most \((L+6)a+h\), because \(L\lambda\) may be large but a single real job was rounded up by less than \(h\), so the real-job bound sharpens to \(4a+La+h\). The total real work on the copies is therefore at most \(hP+2h\). Since \(b_0/P\le U\) and \(P\ge1\), the first assignment has makespan at most \((1+10\lambda)U\) in either case.

Lemma~\ref{lem:sens} gives bounded variation within the epoch. Indeed each changed configuration costs at most a constant times \(a\), and each change of a real count costs at least \(\mu a\) in input work. Keep identical configurations on the same machines, then keep common slots in the others. The artificial counts obey the variation estimate above. The matrix size, configuration set and coefficients in units of \(h\) depend only on the fixed parameters.

\paragraph{Second assignment.}
There are at most \(W/(Ja)\le (5/2)m'R/J\) jobs of size at least \(Ja\). Choose a speed \(s_*\) of maximum multiplicity among the ordinary speeds. Its multiplicity is at least \(m'/k\) when the branch is used. Retain the pool, the prescribed work, and just the ordinary speeds strictly faster than \(s_*\). Supply the fallback option at speed \(s_*\). If the parent already has a fallback option its speed is no greater than \(s_*\), by construction. In a comparison assignment all jobs from removed speeds or the former fallback can be put singly at speed \(s_*\). Thus the recursive call is feasible at the same \(U\) and the number of ordinary speeds strictly decreases. Map its fallback jobs to distinct machines at speed \(s_*\), keeping surviving assignments whenever possible. There are enough machines by the count bound. This establishes bounded variation inductively for the second assignment.

\paragraph{Combining the two assignments.}
On each finite machine let \(P_i\) be the work above \(La\) in the second assignment. Let \(X_i\) and \(Y_i\) be the works of the overlap in the second and first assignments, respectively. All work variables here exclude \(b_0\). Apply \eqref{eq:adjust} to the overlap with upper bound \(\max(X_i,Y_i-P_i)\). If the parent has fallback, give each overlap type an additional count there bounded by the maximum of its two fallback counts. This preserves feasibility of the second assignment. A permitted fallback job has an actual singleton witness in one of the assignments. For each additional count, use the corresponding type equation and a separate upper bound. These variables require only one extra block whose dimension depends on the accuracy and \(R\). As before minimize count distance to the first assignment, including fallback counts. In particular, if there are no jobs above \(La\), the overlap stays exactly as in the first assignment.

Let \(D_i^0\) be the whole first assignment's real work and \(D_i^1=P_i+X_i\) the second assignment's real work on machine \(i\). Keep jobs above \(La\) together with the adjusted overlap. They fit within \(\max(D_i^0,D_i^1)\). Append the remaining first-assignment jobs in decreasing order, stopping at a threshold between \((1+\lambda)\max(D_i^0,D_i^1)\) and \((1+2\lambda)\max(D_i^0,D_i^1)\). By Lemma~\ref{lem:prefix} the entire retained prefix has bounded variation. A rejected job has size below \(Ja\), and rejection can occur only if some job exceeds \(La\). In that event \(Ja\le JR U/L\le\lambda U\). Original jobs below \(\mu a\) are of size at most \(3\lambda U\). These two sets constitute the additional jobs. If fallback is present put them singly there. Otherwise apply Lemma~\ref{lem:balance} on all finite machines with parameter \(\lambda\), including the prescribed work as part of the base. The total average is at most \(U\), and the smallest finite speed is at least one.

The common prescribed work can be added back after taking the machine-wise maximum, since both assignments have the same baseline. More explicitly, let \(A'\ge1\) be the recursive factor. Before adding the small jobs the time is at most \((1+2\lambda)\max\{1+10\lambda,A'\}U\). Balancing compares this with \((1+\lambda)U\) and adds at most \(6\lambda U\). With fallback, the newly assigned singleton jobs take at most \(3\lambda U\) each instead. Both calculations give at most \((1+30\lambda)A'U\). Each epoch restart is paid by variation in the active work and baseline. There are at most \(k\) decreases of the speed count and one terminal call. Thus \((1+\rho/10)(1+30\lambda)^{k+1}\le1+\rho\). All dimensions used above are bounded by functions of \(R,b,1/\rho\). The number of pool copies and of artificial jobs is polynomial times such a function because \(P<M\) in this branch. This proves the lemma.
\end{proof}

\section{Constructing a window schedule}\label{sec:local}
We now prove Proposition~\ref{prop:windows}. It is possible for a window to contain an arbitrarily large ratio of speeds, even with no large increase in cumulative speed. We first explain how to separate two groups when few machines, measured by total speed, lie between them.

\subsection{Separation at a light interval of speeds}
Use a local accuracy \(0<\alpha<1/10\). The fast group has total speed \(P'\), all its machines have speed at least \(v\), and it may include the current pool with prescribed work \(b_0\). The intermediate group has total speed at most \(\alpha P'\). Every remaining machine has speed at most \(\alpha^2v\). The three groups partition the available machines. Take
\[
                        r=\left\lceil\frac{P'}{\alpha v}\right\rceil .
\]
Use the first \(r\) jobs on the fast and intermediate groups. Use the other jobs on the remaining machines and a new pool of speed \(P'\) with prescribed work \(b_0+W_r\). In this paragraph ranks and \(W_r\) refer to the current subproblem. Both calls have bounded input variation, since there is just one rank boundary and the prescribed work changes by at most the changes of its summands.

\begin{lemma}\label{lem:gap}
If the original subproblem is feasible at \(U\), both new ones are feasible at \(U'=(1+4\alpha)U\). Every job in the second call has size at most \(2\alpha vU\). If the two calls have ratios at most \(A\ge1\) at \(U'\) and bounded variation, they can be combined with bounded variation and ratio at most \((1+12\alpha)A\) at \(U\).
\end{lemma}
\begin{proof}
At most \(r\) jobs can exceed \(2\alpha vU\), since all such jobs are on the fast and intermediate groups, of speed at most \((1+\alpha)P'\) together. In a comparison assignment, the first \(r\) jobs placed on the remaining machines there have aggregate work at most
\[
 r\alpha^2vU\le 2\alpha P'U .
\]
Move these to the fast group one by one on a machine of least current completion time, having discarded jobs beyond rank \(r\). Before each placement the smallest completion time is at most \((1+2\alpha)U\), and the last job adds at most \(\alpha^2 U\). This proves feasibility of the first call.

For the other call keep the jobs after rank \(r\) that originally used remaining machines. In its pool count all work originally on the fast and intermediate groups, including the prescribed work, and the first \(r\) jobs originally on remaining machines. The total is at most \((1+\alpha)P'U+2\alpha P'U\). This proves the other feasibility claim.

Realize the second call's actual pool jobs on the fast group by Lemma~\ref{lem:balance} with parameter \(\alpha\). The first call supplies the prescribed loads there. Their sum is at most \(b_0+W_r\), and hence the new average is at most \(AU'\). Each added job contributes at most \(2\alpha U\) to time. Together with the two calls' guarantees this gives \((1+\alpha)AU'+4\alpha U\le (1+12\alpha)AU\). The changes of the prescribed loads for balancing are bounded by the changes of the first assignment and \(b_0\). The changes of the additional jobs are bounded by those of the second assignment. This also verifies the migration claim.
\end{proof}

\subsection{Finding a bounded number of separations}
Write the window as \((r_a,r_c]\), allowing \(a=0\). For the last window take \(c=\max(a,H)\) and keep all ranks above \(r_a\) without an upper limit. In every case \(p\le u_aT\) on this window.

First discard machines of speed below \(e u_c/1000\) in a window with finite right endpoint. In comparison with a feasible schedule at \(T\), the jobs formerly on these machines have total work at most \(r_c e u_c T/1000\le 2e S_cT/1000\). Greedy placement on \(F_c\) adds at most \(3eT/1000\) in time, by the argument for the first call in Lemma~\ref{lem:gap}. For the final window all speeds are already greater than \(u_c\). \added{In every window,} pool all machines faster than \(1000u_a/e\) if any exist. Their schedules can be combined on the pool without loss. At the end we realize its jobs by Lemma~\ref{lem:balance} with zero prescribed work and parameter \(e/1000\). Every such job has size at most \(u_aT\), so the last additive time in this operation is at most \(2eT/1000\).

It remains to solve the intervening problem. For clarity we give details on how many separations are needed, since a factor per speed class would invalidate the migration bound.

\begin{lemma}\label{lem:decomp}
After the two end modifications above, at most a constant number of applications of Lemma~\ref{lem:gap} reduce the window to calls of Lemmas~\ref{lem:dominant} and~\ref{lem:bounded}. The constant number can be taken to be \(40\), independently of \(\alpha\). The speed ratios in Lemma~\ref{lem:bounded} and the ratios to the pool in Lemma~\ref{lem:dominant} may depend on \(\alpha,e,G,K,F\).
\end{lemma}
\begin{proof}
Consider the speed indices from \(\max(1,a)\) to \(c\). On this range the cumulative speeds of machines strictly faster than \(u_h\) are the original \(S_h\), including the full speed of the initial pool. By Lemma~\ref{lem:scan} they consist of at most nine runs on which the speed sum increases by at most a factor \(C\). Steps between runs change the speed threshold by only a factor \(b\), regardless of the jump in speed sum.

Choose an integer \(\kappa\) with \(b^{-\kappa}\le\alpha^2\) and an integer \(N\) with \((1+\alpha/2)^N>C\). In any run of at least \(N\kappa\) steps, among the first \(N\) disjoint intervals of \(\kappa\) steps one has
\[
                          S_{h+\kappa}-S_h\le (\alpha/2) S_h .
\]
Otherwise multiplication of the \(N\) ratios contradicts the choice of \(N\). At such an interval use fast speeds \(>u_h\), intermediate speeds in \((u_{h+\kappa},u_h]\), and remaining speeds \(\le u_{h+\kappa}\). For a run longer than \(3N\kappa\) select one such interval near its beginning and another in its last \(N\kappa\) steps. Leave shorter runs uncut. These are at most eighteen separations. Process them in speed order, always splitting the remaining slower subproblem. When a previous intermediate group has been removed, its speed is absent from subsequent fast pools. The factor \(1/2\) in the selection test accounts for this change. For \(\alpha\le1/100\) the total removed speed before any selected \(h\) is at most \(18(\alpha/2)S_h\), since speed sums are nondecreasing. Thus the current fast speed is at least \(S_h/2\), and the test in Lemma~\ref{lem:gap} holds with \(\alpha\). At the next cut the existing pool belongs to the fast group, since it contains the speed of at least one original machine faster than the preceding upper threshold. Thresholds within a selected interval use the original speeds in the indicated open or closed ranges, which accounts for equal speeds.

The subproblem lying between the two selected intervals of one long run has a pool of speed at least half the earlier speed sum. Its total speed is at most the later speed sum times a constant, since the upper call at the later cut also contains that cut's intermediate group. The ratio is at most \(2C\). Apply Lemma~\ref{lem:dominant}. All other subproblems traverse only boundedly many speed steps. Indeed each short run has at most \(3N\kappa\) steps, an end piece of a long run has at most \(N\kappa\), and there are at most nine runs. The speed factors at the initial and final modifications are bounded in terms of \(e,b\). Thus the ratio between the largest and smallest ordinary speeds in each such call is bounded. A pool, if present, is at least as fast as the largest ordinary machine. At the initial end all jobs have size at most \(u_aT\), and at each new beginning they have size at most \(2\alpha vU\) by Lemma~\ref{lem:gap}. The ratio of \(u_a\), or of the preceding \(v\), to the smallest ordinary speed in the call is bounded by the same step count with the end factors included. After normalizing, increase \(R\) to cover these bounds. This checks the job-size hypothesis of Lemma~\ref{lem:bounded}. A call with only a pool uses Lemma~\ref{lem:dominant}, and a call without machines is necessarily empty at a feasible comparison time.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:windows}]
Use \(\alpha=e/10^5\) and accuracy \(\alpha\) in the terminal calls. Starting with \(U=(1+3e/1000)T\), pass the enlarged comparison times of Lemma~\ref{lem:gap} down the recursion. These are analysis bounds only. By the preceding lemmas and the final distribution of the initial pool, the ratio relative to \(T\) is at most
\[
 (1+e/1000)(1+3e/1000)(1+12\alpha)^{40}(1+\alpha)+2e/1000
 \ \le\ 1+e .
\]
For example, bound the product by the exponential of the sum of its increments and use \(\exp(x)\le1+2x\) for \(0\le x\le1\). All ranks are fixed by the speeds. Every recursive split has bounded variation and the recursion depth is bounded in terms of the accuracy. Hence both the variation and the running time have the stated bounds.
\end{proof}

\section{An overlap at a large increase}\label{sec:fast}
Here \(a=h-1\), the common ranks are \((r_a,r_{h+1}]\), and the reserved machines have speed greater than \(u_h\). The right window may contain far more jobs than the left part before the overlap. Replacing the whole overlap when one large job changes would be expensive. We therefore modify the assignment \(Y\) of the right window only where needed.

\begin{proof}[Proof of Proposition~\ref{prop:seam} for a large increase]
Use the work \(V\) in \eqref{eq:sample} and keep a threshold \(\omega\) between \(x\) and \(2x\), where
\[
             x=\frac{2V+\sum_i P_i}{r_a}.
\]
When \(x=0\) the overlap is empty. Otherwise \(p_{(r_a+1)}\le\omega\le 18u_aT\), by \eqref{eq:ranks} and \eqref{eq:sample}. Set \(C_0=20b^2\). Call an overlap job large here if its size is at least \(\omega/C_0\). Every other overlap job satisfies
\begin{equation}\label{eq:tinysharp}
                    p<\omega/C_0\le e u_h T .
\end{equation}

Restrict the two overlap assignments to these large jobs, denoting their works by \(X_i^+,Y_i^+\). Apply \eqref{eq:relax} with \(v=\omega/C_0\) and with the preceding work \(P_i\). If the overlap is nonempty, every preceding job is at least as large as its largest job. If it contains no large job simply use \(Z=0\). In the other case \(P_i\) is a sum of grid sizes at least \(v\). By \eqref{eq:relax} and Lemma~\ref{lem:pairs}, the assignment \(Z\) satisfies
\[
 P_i+Z_i\le(1+e/4)L_i,\qquad
 \sum_i |Z_i-Y_i^+|\le g_{C_0}\sum_iP_i .
\]
Append the smaller overlap jobs from \(Y\) in decreasing order. Before truncation the excess relative to \(Y_i\) is
\begin{equation}\label{eq:sharpE}
            E_i=(P_i+Z_i-Y_i^+)_+,\qquad
            \sum_i E_i\le 3(1+g_{C_0})S_aT .
\end{equation}
Keep a prefix of the combined list, including \(P_i\), at a threshold in \([(1+e)L_i,(1+2e)L_i]\). Since the preceding and the large jobs together fit within \((1+e/4)L_i\), only jobs satisfying \eqref{eq:tinysharp} can be rejected. Direct them to index \(h\).

If any job fails, the pre-truncation load exceeds \((1+e)L_i\). Since \(Y_i\le L_i\), this implies \(E_i>eL_i\). The work rejected, including the first failing job, is at most \(E_i+L_i\), because a single appended job is at most \(L_i\). Therefore the total rejected work is bounded by \((1+1/e)\sum_i E_i\). The final \(D_i\) of \eqref{eq:D} is at most \(E_i\). Fix
\begin{equation}\label{eq:G}
           G=\left\lceil \frac{100(1+g_{C_0})}{ed}\right\rceil .
\end{equation}
The test \(S_h>G S_a\) proves all work bounds.

\paragraph{Variation at and between resets.}
When \(\omega\) is fixed, \eqref{eq:relax} has fixed size range, and changes of large counts and of preceding work have the variation bound proved there. Apply the prefix lemma to the combined list. At a reset of \(\omega\) many jobs may change classification. Compare the entire untruncated overlap, on either side of the reset, with its own assignment \(Y\). By \eqref{eq:dist} its distance, after retaining common slots, is at most a constant times \(\sum_iP_i\). Thus the change is bounded by the change of \(Y\) and a constant times the two preceding works. These two works are at most \(r_a\) times the corresponding values of \(x\). Their sum over resets is bounded by the variation of \(2V+\sum_iP_i\), up to a constant by the threshold rule. A transition to or from zero obeys the same bound. The threshold based on \(L_i\) is independent of \(\omega\). Matching labels before prefix truncation and using Lemma~\ref{lem:prefix} proves bounded variation also for the rejected jobs. This argument explains the inclusion of the preceding work in \(x\).
\end{proof}

\section{An overlap at a gradual increase}\label{sec:smooth}
Put \(a=h_1\), \(t_j=r_{h_j}\) and \(Q_j=S_{h_j-1}\), \(1\le j\le K\). Refer to ranks \((t_j,t_{j+1}]\) as part \(j\), for \(j<K\). The reserved index for this part is \(h_j-1\). We have
\begin{equation}\label{eq:smoothsizes}
 Q_{j+1}\ge2Q_j,\quad S_{h_j}\le GQ_j,\quad
 W_{t_j}\le3GQ_jT,\quad p_{(t_j+1)}\le e u_{h_j-1}T .
\end{equation}
The number \(Q_K/Q_1\) is at most \(C\) from Lemma~\ref{lem:scan}. In particular the work of the entire overlap is bounded by \(3GC Q_1T\). The constant can be large. We will not charge this full amount to the reserve at \(Q_1\).

\subsection{A fractional assignment at a fixed state}
Start with \(K\) assignments indexed by \(\ell=1,\ldots,K\). Assignment \(\ell\) takes the overlap through \(t_\ell\) from the left, and the rest from the right. On machine \(i\) keep the preceding work \(P_i\) and the chosen left jobs. Append the chosen right jobs in decreasing order, stopping when the next job would take the total above
\[
                            H_i=\max(P_i+X_i,Y_i).
\]
Call the resulting overlap configuration \(C_{i\ell}\). Here a configuration is just the multiset of jobs retained on this machine, labelled by their part and size. For each fixed \(\ell\), no job appears twice. Write \(A_{i\ell}\) for the preceding work plus the chosen left work.

If a right job fails then \(A_{i\ell}>0\), since the right jobs alone fit. A failing right job is no larger than any job contributing to \(A_{i\ell}\). The rejected work is therefore at most \(2A_{i\ell}\), including the first failing job. Also
\[
 (P_i+\vol(C_{i\ell})-Y_i)_+\le A_{i\ell}.
\]
Average the \(K\) assignments with equal weights. Let \(Z_\ell=\sum_i A_{i\ell}\), which is the work of the left window through \(t_\ell\). Since part \(j\) can be rejected only when \(\ell\le j\), the average unassigned work in part \(j\) and the average total excess are bounded, respectively, by
\begin{equation}\label{eq:average}
                  \frac{2}{K}\sum_{\ell\le j} Z_\ell,
                  \qquad \frac{1}{K}\sum_{\ell=1}^K Z_\ell .
\end{equation}
For example, the first is at most \(12G Q_jT/K\). The doubling of the \(Q_\ell\)'s is used here. Simply bounding all the \(Z_\ell\)'s by the work at the final cut would give too much error for the first part.

\subsection{Integral assignment at the same state}\label{sec:roundmix}
Let
\[
 \begin{gathered} K=\lceil 10^6G/d\rceil,\qquad
 \xi=d/(10^6G),\\
 D_0=2+K+Kb(4+\lceil\log_2(1/\xi)\rceil),\qquad
 F=\left\lceil10^6(D_0+1)/(\xi d)\right\rceil .\end{gathered}
\]
These definitions use only the already fixed \(e,G\). Let \(p_0\) be the largest overlap size, with value zero if the overlap is empty. The construction below produces an integral partial assignment \(R^0\) satisfying
\begin{align}
  P_i+R_i^0 &\le (1+2\xi)H_i, \label{eq:round1}\\
  \text{unassigned work in part }j
     &\le \frac2K\sum_{\ell\le j} Z_\ell+
                      (4D_0/\xi+1)p_0,                    \label{eq:round2}\\
  \sum_i(P_i+R_i^0-Y_i)_+
     &\le \frac1K\sum_{\ell=1}^K Z_\ell +4\xi Z_K .        \label{eq:round3}
\end{align}
The last inequality uses \(\sum_i H_i\le 2Z_K\). If the overlap is empty, the excess is \(\sum_iP_i=Z_K\), so the assertions hold directly.

\paragraph{Rounding the choices on machines.}
Ignore machines with \(H_i=0\). Group the rest by powers of two \(U\) such that \(U/2<H_i\le U\). Within such a group mark jobs of size \(p>\xi U\) as large and the others as small. For \(U\le p_0/\xi\), take variables \(x_{i\ell}\ge0\), with \(\sum_\ell x_{i\ell}=1\) on each machine in the group. Impose the following additional equalities for this group, using the totals of the uniform average as right-hand sides.
\begin{enumerate}
\item Keep the number of large jobs of each part and size.
\item Keep the total work of small jobs of each part.
\item Keep the sum of \((P_i+\vol(C_{i\ell})-Y_i)_+\,x_{i\ell}\) over machines and choices.
\end{enumerate}
Each coefficient is determined by the choice before solving the linear program. There are at most \(D_0\) additional rows, by the grid bound on \((\xi U,U]\). Find a vertex starting from the feasible average, for example by eliminating column dependencies while maintaining nonnegativity. At most \(D_0\) machines have more than one positive variable. Indeed every machine needs one positive variable and the total number of positive variables is bounded by the row count. Keep the chosen configuration on each integral machine. On the other machines discard the entire fractional overlap, retaining \(P_i\). This only decreases excess. The lost work, summed over these dyadic groups, is at most \(2D_0p_0/\xi\).

For \(U>p_0/\xi\) all jobs are small. Use the average work of each part directly as that machine's quota of small work. The positive part is convex, so the resulting excess is at most the average excess. On the integral machines above use the small work in the chosen configuration as the corresponding quota. A discarded machine has zero quotas.

\paragraph{Making the small jobs integral.}
One job type, given by its part and its size, can be large in one group and small in another. We therefore account for actual jobs across all groups before rounding. Take the large jobs for the retained configurations first. For each type, each group's retained large count is at most that group's original fractional count of that type as large. Consequently the remaining jobs of the type are sufficient for all its fractional small occurrences in the uniform average. In each group and part the small quotas together are at most the former small volume there. Use that part's original fractional small work in this group to fill the quotas in arbitrary order, cutting jobs fractionally as needed. This is possible since every such job is small throughout the group. Match the fractional demands of a type to actual remaining copies of that type. Place all unused fractions in an extra bin for their part. The total volume in the extra bins is the former average rejection plus the loss on discarded machines.

For completeness, on each machine and extra bin order its fractions by nonincreasing job size and divide the list into slots of one unit of fractional job count, except possibly the last. Connect each job to the slots containing a fraction of it. The fractions give a bipartite fractional matching covering all jobs. For any subset of jobs the adjacent slots have capacity at least the size of the subset, since they receive all its fractions. Hall's theorem therefore gives an integral matching covering all jobs, computable by the augmenting path algorithm. On each machine, the size assigned to any slot after the first is at most the fractional work of the preceding full slot. Thus the increase of work is at most one largest eligible job. This is the slot argument of~\cite{st}. It gives an increase of at most \(\xi U\le2\xi H_i\) on machine \(i\), and at most \(p_0\) for each extra bin. Matching to an extra bin means that the job is unassigned. Together with \eqref{eq:average} and the loss on discarded machines this proves \eqref{eq:round1}--\eqref{eq:round3}. We have allowed a factor two of slack in the loss term in \eqref{eq:round2}.

\subsection{Maintaining the assignment after changes}
\begin{proof}[Proof of Proposition~\ref{prop:seam} for a gradual increase]
An integral assignment from the preceding construction can change considerably after a small edit. Use it as the initial assignment of an epoch. The quantities at the start of the epoch have superscript \(0\). Let \(B^0=Z_K^0+V^0\) and use as the change budget
\[
     \theta B^0,\qquad \theta=\frac{ed}{10^7 GC}.
\]
Charge the variation of the left and right tables, including labels, and the rank sample. Restart when this budget is reached. If \(B^0=0\), the entire preceding part and overlap are empty and we start anew when either the input in these ranks or the sample becomes positive. The assignment to be reconstructed has work at most the old \(B^0\) plus the changes, so the restart costs are covered.

Within an epoch keep only surviving slots, matching by part and size, of the original integral assignment \(R^0\). Fill no vacated slots except by equal jobs of the same part. Let \(\widehat R_i\) be the work retained before a final truncation. For this rule one can keep the smaller of the original slot count and current count in each part and size, retaining the previously filled slots first. If some slots were originally missing, any unmatched current jobs are unassigned. On each machine retain a prefix of \(P_i\) followed by these jobs at a threshold in \([(1+e)L_i,(1+2e)L_i]\). The preceding jobs fit and are never removed. Direct unassigned jobs from part \(j\) to \(h_j-1\), except that the extra rejections from this final truncation can all go to \(h_1-1\). For definiteness direct those extra rejections to \(h_1-1\). Their sizes satisfy the required bound by \eqref{eq:smoothsizes}.

Here are estimates using the \emph{current} \(T\). If \(B^0>0\), let \(E\) be the accumulated changes in this epoch. The inequalities \(B^0\le Z_K+V+2E\), \(Z_K+V\le 6GC Q_1T\) and \(E\le\theta B^0\) give
\begin{equation}\label{eq:E}
             E\le 12\theta GC Q_1T,\qquad
 Z_\ell^0\le3GQ_\ell T+E,\qquad
 p_0^0\le 2(V+E)/r_a\le8s_1 T .
\end{equation}
For the last inequality use \(V\le3S_a T\), \(r_a\ge S_a/u_a\), \(S_a\ge Q_1\), and \(u_a\le s_1\). No comparison of old and new optimal times was used.

By \eqref{eq:round2}, the unassigned work of part \(j\) before final truncation is at most
\[
      (12G/K)Q_jT + 3E + (4D_0/\xi+1)\,8s_1T .
\]
Indeed the old average uses the estimates for \(Z_\ell^0\) and the extra unmatched volume is at most \(E\). Since \(Q_j\ge Q_1\ge F s_1\), this sum is at most \(d Q_j T/4\). By \eqref{eq:round3} and \eqref{eq:E}, the total excess relative to the current \(Y\) is at most
\[
       (6G/K)Q_K T + (3+4\xi)E +12\xi G Q_K T
                       \le d Q_K T/4 .
\]
Here \(\widehat R_i\le R_i^0\) and changes in \(P,Y\) cost at most \(2E\). Truncation decreases this excess.

Finally, by \eqref{eq:round1} and \(H_i^0\le L_i^0\), the sum of positive differences between \(P_i+\widehat R_i\) and \((1+2\xi)L_i\) is at most \(4E\). On a machine where the first failing job is encountered, its positive difference is greater than \((e-2\xi)L_i\). The rejected work is at most this difference plus the size of the first failing job. Although its machine may have changed since the epoch started, its size is at most the tentative work \(P_i+\widehat R_i\), which is at most \((1+2\xi)L_i\) plus the positive difference. Thus the total extra rejection is at most
\[
            4E\left(2+\frac{1+2\xi}{e-2\xi}\right)
                      \le d Q_1 T/4 .
\]
This derivation also covers \(L_i=0\). The two rejection bounds and the excess bound prove \eqref{eq:seam} and the reserve conditions. Within the epoch the prefix lemma and slot matching bound variation. Across epochs we use the restart budget. This completes the proof.
\end{proof}

\section{Proof of the makespan guarantee and the migration bound}\label{sec:finish}

\subsection{The complete update}
We summarize the operations in execution order. All comparisons with \(T\) in the proofs certify bounds and are unnecessary in the implementation.
\begin{enumerate}
\item From the speeds and \(\eps\), prepare the thresholds, the scan in Section~\ref{sec:scan}, the windows, their overlaps and the reserved groups. This step is done once.
\item Update the rounded multiplicities in rank order, preserving equal roles. Update the rank samples and all window schedules by Proposition~\ref{prop:windows}.
\item For every overlap apply Section~\ref{sec:fast} or Section~\ref{sec:smooth} to the two unmodified window schedules. Use the resulting partial assignment on the overlap. Outside the overlaps keep the unique window assignment. Record the jobs directed to the reserved groups.
\item On each machine truncate the resulting list in rank order with the global threshold below. Send the rejected jobs to the group specified below. Use Lemma~\ref{lem:balance} on each reserved group for all the jobs it receives, with zero base work for this separate assignment.
\item Superpose the retained and additional assignments. Retain all common slots at their previous machines and fill remaining slots by actual jobs of the indicated rounded sizes. Use their true processing requirements.
\end{enumerate}

\subsection{Bounding the work that reaches each group}
Fix a machine \(i\) and denote by \(L_i^*=\max_A A_i\) its largest full work among all window schedules. Use the value zero for an empty list. The tentative assignment after step 3 contains at most one copy of each job. For a rank \(r\), let \(\Lambda_i(r)\) be its cumulative work up to and including rank \(r\). For overlap number \(z\), let \(D_i^z\) be its excess from \eqref{eq:D}. Then
\begin{equation}\label{eq:tel}
 \Lambda_i(r)\ \le\ (1+3e)L_i^* +\sum_{z:\ r'_z<r} D_i^z .
\end{equation}
To verify this, before the first overlap we have the first window schedule. Suppose that before an overlap the running work is at most the preceding work \(P_i\) of its left window plus the excesses of completed overlaps. At any point inside this overlap we add at most \(R_i\). Apply \eqref{eq:seam} to get \eqref{eq:tel}. Just after the overlap use \(P_i+R_i\le Y_i+D_i^z\). Adding the unique intervening jobs now gives the work of the right window through the current rank, plus the old excesses and \(D_i^z\). This proves the induction. In particular an excess first appears \emph{after} its overlap.

Take the longest prefix on the machine with work at most a threshold in \([(1+4e)L_i^*,(1+5e)L_i^*]\). Every later job is rejected, even if it would fit individually. If a rejection has occurred by rank \(r\), set \(D=\sum_{z:\ r'_z<r}D_i^z\). Inequality~\eqref{eq:tel} implies \(D>eL_i^*\). Each single tentative job has work at most \((1+3e)L_i^*\), by the window or overlap bound. The rejected work through \(r\) is at most the amount above the threshold plus the first failing job, hence is bounded by
\begin{equation}\label{eq:rejected}
                D+(1+3e)L_i^*\le (1+2/e)D .
\end{equation}
In particular no job is rejected before the first overlap has been completed.

For an overlap \(z\), consider all ranks after its end through the end of the next overlap, or to the end of the list if there is no next overlap. Send the jobs rejected at these ranks to the last reserved index \(j_*\) of \(z\). Each has size at most \(e u_{j_*}T\) by \eqref{eq:ranks}, since the last rank of the overlap is \(r_{j_*+1}\) in both cases. Sum \eqref{eq:rejected} over machines at the end of the indicated interval. This bounds even the cumulative rejected work by
\[
             (1+2/e)d\,T \sum_{y\le z}S_{j_*(y)}
                      \le 2(1+2/e)d S_{j_*} T .
\]
Here \(j_*(y)\) is the last index of overlap \(y\), and the reserved speed sums at least double. Including the local rejections of Proposition~\ref{prop:seam}, every group \(j\) receives at most \((3+4/e)d S_j T\) work, each job of size at most \(e u_jT\). If no overlap was selected, the original single schedule is retained.

\subsection{The final calculation}
Each group has speed at least \(S_j/2\) and minimum speed at least \(u_j\). With parameter \(e\), Lemma~\ref{lem:balance} assigns its additional jobs in time on each machine at most
\[
             \bigl(2(1+e)(3+4/e)d+2e\bigr)T\le3eT .
\]
These groups are disjoint. Since \(L_i^*\le(1+e)s_iT\), the completed schedule has makespan on the true jobs at most
\[
 \bigl((1+5e)(1+e)+3e\bigr)T
 \ \le\ \bigl((1+5e)(1+e)+3e\bigr)(1+e)\OPT
 \ \le\ (1+\eps)\OPT .
\]
This also proves that every job has been accounted for. A job is either in a unique part of a window or in an overlap, and then either retained or sent to exactly one additional assignment.

\paragraph{Summing the changes.}
For a prefix of updates put \(V_\tau=\sum_{t\le \tau}v_t\). The rounded updates have total work at most \((1+e)V_\tau\). The rank-change lemma, applied to all parts of the partition and to the samples, gives total input variation \(\OO(V_\tau)\). Each part occurs in at most two windows. Proposition~\ref{prop:windows} therefore gives \(\OO(V_\tau)\) for the sum of all window schedule variations. A window is used by at most two overlaps. In particular the charge for reconstructing an overlap in Section~\ref{sec:smooth} can use changes of both neighbouring schedules without repeated charging along a sequence of windows. Proposition~\ref{prop:seam} bounds the sum of all changes in step 3 by \(\OO(V_\tau)\).

For step 4, the change in a maximum of work values is at most the sum of their absolute changes. Thus the variation summed over the \(L_i^*\)'s is at most the sum of window variations. The prefix lemma bounds all retained and rejected changes by \(\OO(V_\tau)\). The destination of a rejection depends on its fixed rank part and the stage at which it was rejected. Using these parts as labels bounds the changes in every directed multiset, summed over all groups. Lemma~\ref{lem:balance} adds only another parameter-dependent factor. Finally, matching common slots of each rounded size on each machine bounds physical migration by the variation of the resulting assignment plus the possible equal-size exchange on a deletion. True works are no larger than their rounded values. This proves \eqref{eq:mig}. In particular the analysis does not multiply the migration bound by the number of ranks, windows, or speed thresholds.

\paragraph{Computation time.}
The scan can use \(O(1+\log(s_1/s_m))\) levels, polynomial in the binary input length. Indices \(r_h\) are stored in binary and intervals beyond the present job count need no expansion. The fixed grid uses \(O(b)\) values per binary order of magnitude. For any one overlap the integer programs are covered by Lemma~\ref{lem:sens}, and the linear systems and matchings of Section~\ref{sec:roundmix} have polynomial dimension times a function of \(1/\eps\). In the integer programs exact work is divided by a grid unit only for jobs of bounded ratio, or for right-hand sides capped at the total work of such jobs. In the first assignment of Lemma~\ref{lem:bounded} the artificial counts are bounded by \((L+6)P/(\mu\lambda)\) and \(P<M\le m'R\). Thus the variable bounds needed for computation are polynomial in the input length times a parameter-dependent constant. A recursive call with an unlimited fallback uses only actual active jobs as positions. The number of subcalls per window is bounded in terms of the accuracy. As the input is given explicitly, a matching or a fractional allocation can use a separate index for each current job. All other operations, including the offline calls in Lemma~\ref{lem:dominant}, have a polynomial exponent independent of it. One may use rational arithmetic throughout. Stored thresholds and epoch data are obtained from input works and speeds, fixed rational factors and sums of their changes. The counts, grid exponents and rational data have bit lengths polynomial in \(|I_\tau|\) times a function of the accuracy. No enumeration of an interval of integer values up to the speed ratio is used. This proves Theorem~\ref{th:main}.

\subsection{An explicit, conservative parameter bound}\label{sec:params}
We give the calculation because a fixed polynomial degree in the input length is important here. In this subsection write \(\mathcal E=2^{O(b\log b)}\) and \(\mathcal D=2^{\,2^{O(b\log b)}}\). The constants implicit in these two expressions may increase from line to line. A product of \(\mathcal E\) factors each bounded by \(\mathcal D\) is still bounded by \(\mathcal D\). All logarithms in the estimates are to base two.

\begin{enumerate}
\item In Lemma~\ref{lem:pairs} the number of rows is \(O(b\log b)\), and the column norm is bounded by four. Thus \(g_{C_0}\le \mathcal E\) for the selection of \(G\) in \eqref{eq:G}. The sensitivity of the actual optimizer of \eqref{eq:relax} can be larger. It does not enter \(G\).
\item Hence \(G,K,F,1/\xi,D_0\le \mathcal E\), \(\log C\le \mathcal E\), and the number of grid steps in any bounded-speed piece of Lemma~\ref{lem:decomp} is at most \(\mathcal E\). In fact \(N=O(\alpha^{-1}\log C+1)\) suffices there. We obtain \(R\le \mathcal D\) and \(k=O(1+\rho^{-1}\log R)\le \mathcal E\) distinct ordinary speeds in Lemma~\ref{lem:bounded}. The reciprocal local accuracies are bounded by \(\mathcal E\). The nonrecursive calls of Lemma~\ref{lem:dominant} use the offline scheme of~\cite{jansen}, with accuracy-dependent work \(2^{O(\rho^{-2}\log^3(1/\rho))}\) up to constant changes of accuracy, hence within \(\mathcal D\).
\item In Lemma~\ref{lem:bounded}, \(J,L\le \mathcal D\). The number of grid types over the entire first range is \(O(b(1+\log(L/\mu)))\le \mathcal E\). Each configuration has at most \(\mathcal D\) entries counted with multiplicity, so the number of distinct configurations is at most \(\mathcal D\) as well. The count program has at most \(\mathcal E\) rows and coefficients of magnitude at most \(\mathcal D\). To implement Lemma~\ref{lem:sens} here, take each variable as a separate one-dimensional block with no local equations. All count equations are common. The bound \(\mathcal B(r,\Delta)\), for \(r\le \mathcal E,\Delta\le \mathcal D\), is at most \(\mathcal D\), since its logarithm is \(O(r\log((r+1)(\Delta+1)))\). The number of common states and the effort per state are bounded by \(\mathcal D\) times a fixed polynomial in the input length. This choice avoids enumerating vectors of dimension equal to the full configuration count.
\item For both \eqref{eq:adjust} and \eqref{eq:relax}, including distance equations, the row counts and local dimensions are at most \(\mathcal E\), and \(\Delta\le \mathcal D\). Both applications of \(\mathcal B\) and the bounded move enumeration cost at most \(\mathcal D\) times a fixed polynomial. The lexicographic objectives have at most \(\mathcal D\) digits in a base of polynomial bit length times \(\mathcal D\). In the augmentation bound only the bit length of the objective range enters. The linear systems for rounding have dimensions polynomial in \(K,b,\log(1/\xi)\) times a fixed polynomial in the input length.
\item The variation factors introduced by rounding, matching, prefix and epoch resets, relative thresholds, integer programming and the lookup of configurations are bounded by \(\mathcal D\) at each recursion level. This follows from the indicated grid ratios, inverse tolerances, \(g_0\), and the ratios of the largest configuration work to the smallest changing work unit. The pool procedure with total speed at most \(CP\) contributes \(O(C/\rho)\). The recursion on ordinary speeds has at most \(\mathcal E\) levels, the other recursions boundedly many. The variation is therefore bounded by \(\mathcal D\) after composition. For computation the local calls are on sublists of jobs with a scalar prescribed work. The original grid sizes are retained throughout. Computation times for distinct calls add, and the length of an auxiliary list is at most the length of the input list, apart from configurations and artificial jobs created just for one local program. Thus recursion does not compound the polynomial exponent.
\end{enumerate}
This proves the stated choice of \(f\). Most of the growth comes from the number of successive rank cuts permitted before an overlap is chosen.

\section{A lower bound for amortized migration}\label{sec:lower}
We next show why the migration bound in Theorem~\ref{th:main} has two exponentials. This section does not require the algorithm or the rounding used earlier. The lower bound concerns any assignment rule meeting the makespan guarantee after every update.

\begin{theorem}\label{th:lower}
Let \(q=1/\eps\). For all sufficiently large \(q\), every fully dynamic \((1+\eps)\)-competitive algorithm for \(Q\parallel C_{\max}\) has amortized migration factor
\[
             \beta\ \ge\ 2^{\,2^{\,\Omega(q\log q)}}.
\]
It suffices to use integer works and speeds. The bound holds even if the global maximum job size is given, or the algorithm knows the update sequence. It applies also to the stronger per-update migration requirement.
\end{theorem}

\paragraph{Construction in brief.}
We use two instances with the same machines. They differ in two jobs on the largest scale. At each scale, an incoming choice between two variants of a job determines the choices for two children. The difference between the two works has a sign. Allowing both signs permits repeated branching with differences of magnitude one or two in suitable units. Except for a final conversion, one binary tree of depth \(k\) produces at least \(2^k\) descendants.

If the construction stopped here, the number of forced changes would be exponential in \(k\). Instead the last machines of a tree have space for a particular variant of a smaller job. The variant left over starts a new tree at the next scale. At the smaller scale, earlier machines can absorb some jobs. We give an integer counting argument that bounds how many branches this can spoil. The fraction lost per scale is exponentially small, so the construction can repeat for exponentially many scales.

The use of a tree to force changes is motivated by the exponential sensitivity construction on identical machines of Deppert, Fischer, Mathwieser and Verschae~\cite{dfmv}. We give all details of the different construction used here. Both of our endpoint instances have exactly the same optimum, and the proof will apply to \emph{every} pair of near-optimal assignments for them.

\subsection{Types, levels and numbers of machines}
Fix a sufficiently large integer \(k\). Our set of signs, including magnitudes, is \(\{-2,-1,1,2\}\). For levels \(i=0,\ldots,k-1\), the two children of a vertex of sign \(a\) at level \(i\) are at level \(i+1\) and have the signs in the following table.
\[
\begin{array}{c|rrrr}
 a&1&-1&2&-2\\ \hline
 \text{children}&(2,-1)&(-2,1)&(1,1)&(-1,-1)
\end{array}
\]
At level \(k\), use one child of the same sign for \(a=\pm1\), and two children of sign \(a/2\) for \(a=\pm2\). These children, at level \(k+1\), are terminal. In every row, including the last conversion, the children sum to the parent sign, and no nonempty proper subset of the children sums to zero. The same number \(R\) of terminals results from starting with a root of sign \(1\) or \(-1\), and \(2^k\le R\le2^{k+1}\).

For an integer \(J\) specified below, there are scales \(h=0,\ldots,J\). At scale \(h\) take \(N_h=2R^h\) roots, half of each sign \(1,-1\). Each generates the tree just specified. Every vertex represents one machine. In particular there are \(N_{h+1}=R N_h\) terminal machines at scale \(h\), even at \(h=J\) where \(N_{J+1}\) is just a count. Exactly half the terminals have each sign. The number of all machines at scale \(h\) is at most \(3R N_h\). Figure~\ref{fig:tree} illustrates the multiplicities. All jobs are eligible on all machines.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
positive/.style={draw=teal,fill=teal!9,text=teal,rounded corners=3pt,minimum width=1.1cm,minimum height=.54cm},
negative/.style={draw=rust,fill=rust!8,text=rust,rounded corners=3pt,minimum width=1.1cm,minimum height=.54cm}]
\foreach \x/\y in {2/4,2/1,7/9,7/6}{
 \draw[navy!75,->] (\x+.5,1.8) -- (\y,1.15);
}
\draw[navy!75,->] (1,.56)--(.05,-.1);
\draw[navy!75,->] (1,.56)--(1.8,-.1);
\draw[navy!75,->] (4,.56)--(3.2,-.1);
\draw[navy!75,->] (4,.56)--(4.55,-.1);
\draw[navy!75,->] (6,.56)--(5.95,-.1);
\draw[navy!75,->] (6,.56)--(7.3,-.1);
\draw[navy!75,->] (9,.56)--(8.6,-.1);
\draw[navy!75,->] (9,.56)--(9.95,-.1);
\node[anchor=east,navy] at (-.7,2.1) {level \(0\)};
\node[anchor=east,navy] at (-.7,.85) {level \(1\)};
\node[anchor=east,navy] at (-.7,-.4) {level \(2\)};
\node[positive] at (2.5,2.1) {\(+1\)};
\node[negative] at (7.5,2.1) {\(-1\)};
\node[positive] at (1,.85) {\(+2\)};
\node[negative] at (4,.85) {\(-1\)};
\node[negative] at (6,.85) {\(-2\)};
\node[positive] at (9,.85) {\(+1\)};
\foreach \x in {.05,1.8,4.55}{\node[positive] at (\x,-.4) {\(+1\)};}
\foreach \x in {5.95,7.3,9.95}{\node[negative] at (\x,-.4) {\(-1\)};}
\node[negative] at (3.2,-.4) {\(-2\)};
\node[positive] at (8.6,-.4) {\(+2\)};
\end{tikzpicture}
\caption{The first two branching steps for one pair of roots. Each vertex is a machine. The two signs below a parent sum to its sign. For example, a parent of sign \(+1\) can obtain a signed contribution \(+1\) from its children only by using both \(+2\) and \(-1\). This forces the two variant choices to agree.}
\label{fig:tree}
\end{figure}

\paragraph{Numerical sizes.}
Use the constants
\[
        D=16(k+2),\qquad A=32^{20}D,\qquad
        B=1024\cdot32^{20},\qquad \eps_k=\frac{1}{100BA}.
\]
Set
\[
           \ell=1+\lfloor\log_B A\rfloor,\qquad
           J=2^{\lfloor k\ell/2\rfloor}.
\]
Thus \(\ell=\Theta(\log k)\) and \(AB^{-\ell}\ge1/B\). A job from \(\ell\) scales below a full machine is still too large to fit in the extra space permitted by the approximation. This observation will supply the factor \(\log q\) in the exponent.

At scale \(h\) we specify nominal works and machine capacities in its own units. To obtain actual works and speeds multiply the specified physical quantities by \(B^{-h}\). Only one job type will have physical work different from its nominal work. We set the comparison makespan to one. The fine part of a job size will encode its level by a single integer between zero and \(k+1\). This linear range is essential for the exponent in the theorem.

The label of a nonterminal vertex is \((i,a)\), and a terminal label is \((k+1,a)\). Assign one colour to each of the eight pairs \((i\bmod 2,a)\) for nonterminals, a separate colour to each terminal sign, and an eleventh colour to an auxiliary job type denoted by \(Z\). Enumerate these colours in any fixed order by \(j=1,\ldots,11\) and give colour \(j\) the code \(32^j\). Write \(c(i,a)\) and \(c_Z\) for these codes. Set \(f_i=i+1\) for \(0\le i\le k\), \(f_{k+1}=0\), and give the auxiliary type the fine part zero. For each vertex label the two variants \(z=0,1\) have nominal work
\begin{equation}\label{eq:jobprice}
               p(i,a,z)=A+D\bigl(c(i,a)+az\bigr)+f_i .
\end{equation}
These are also their physical works in scale units. The two variants \(y=0,1\) of \(Z\) have nominal work \(A+D(c_Z+y)\). Their physical work is smaller by \(yD/B\) if \(h<J\), and is equal to the nominal work on the last scale. Every individual nominal and physical work is between \(A\) and \(1.01A\).

\paragraph{Job multiplicities and the two instances.}
Create one copy of each variant for each vertex, with one exception. In instance \(I_z\), create only variant \(z\) for the two roots at scale zero. In addition create \(N_{h+1}/2\) copies of each variant of \(Z\) at scale \(h\). All copies except the two initial root jobs can have the same identities in \(I_0,I_1\).

\paragraph{Machine speeds.}
Define a nominal target \(C_v\) for each machine corresponding to vertex \(v\). At a nonterminal vertex of label \((i,a)\) with child signs \(a_1,\ldots,a_r\), put
\[
        C_v=p(i,a,0)+\sum_{j=1}^r p(i+1,a_j,1).
\]
Its speed in scale units is \(C_v\). At a terminal vertex of sign \(a=\pm1\), put
\[
 \begin{aligned}
 C_v&=2A+D\bigl(c(k+1,a)+c_Z+\max(a,0)\bigr),\\
 r_a&=\min\{p(0,a,0),p(0,a,1)\}.
 \end{aligned}
\]
The speed in scale units is \(C_v+r_a/B\) if \(h<J\), and \(C_v\) otherwise. Here \(r_a\) is the smaller root work, local to this construction. Every speed in scale units is between \(2A\) and \(3.1A\).

\subsection{Two schedules of makespan one}
Fix \(z\). On each nonterminal machine put variant \(z\) of its own vertex and variant \(1-z\) of each child. Since the child signs sum to the parent's sign, the resulting work is \(C_v\). At a terminal of sign \(a\), put its own variant \(z\) and the auxiliary variant
\[
                       y=\max(a,0)-az .
\]
This is zero or one and exactly half the terminals use each value. The nominal sum is \(C_v\). If \(h<J\), the remaining physical capacity, expressed in units of scale \(h+1\), is
\begin{equation}\label{eq:residuelb}
                  r_a+Dy=p(0,a,1-z).
\end{equation}
Use it for the indicated root variant at the next scale. There are exactly enough terminals of each sign. Thus every noninitial vertex has one variant on its own machine and the other on its parent machine or the corresponding terminal of the preceding scale. All machines are full at time one, including the final terminals. Total work equals total speed, proving \(\OPT(I_z)=1\) in both cases.

\subsection{What near-optimality forces on one machine}
Take any assignment of makespan at most \(1+\eps_k\) for either instance. Consider a machine of scale \(h\). No job of an earlier scale fits, since one such job would have work at least \(BA\) in scale-\(h\) units. The allowed increase above its speed in these units is less than \(1/(20B)\). Call a machine \emph{exact} if the nominal sum of its scale-\(h\) jobs equals \(C_v\). Jobs of later scales are left out of this definition.

\begin{lemma}\label{lem:exactlb}
The nominal sum of the same-scale jobs on every machine is at most \(C_v\). On an exact nonterminal the colours, the sum of the signed parts and the sum of the fine parts agree with those prescribed by its target. An exact terminal holds its own variant \(z'\) and auxiliary variant \(y=\max(a,0)-az'\).
\end{lemma}
\begin{proof}
The main term \(A\) forces at most the intended count of same-scale jobs, namely three or two, since every job has physical work at least \(A\) and each intended nominal work is at most \(1.01A\). With fewer jobs the nominal sum is strictly below \(C_v\).

For the intended count, compare the sums of colour codes. Different sums differ by at least 32. Each signed or auxiliary term has absolute value at most two and the fine terms are less than \(D/16\) each. A nonzero colour difference therefore separates the nominal sums by more than \(10D\). It cannot give an excess that fits, because the terminal addition is at most \(1.01 A/B\), discounts total at most \(3D/B\), and the approximation adds less than \(1/(20B)\). Their sum is less than \(D/10\). Equal colour sums determine the same multiset of colours, since the base is 32 and at most three terms occur.

In the equal-colour case, a nonterminal has no auxiliary job, has integer physical works, and has no terminal addition. Its nominal sum cannot exceed the target by even one. A terminal has exactly a terminal job of its sign and one auxiliary job. The nominal difference from its target is a multiple of \(D\), so a positive difference cannot fit there either.

At equality the signed parts and fine parts agree separately since the fine sums are less than \(D\). For a terminal the signed equation is \(az'+y=\max(a,0)\), as claimed.
\end{proof}

An exact nonterminal cannot accommodate a job of scale \(h+1\), because the only remaining allowance is less than \(1/(20B)\) in its own units. At an exact terminal with \(h<J\), the jobs of scale \(h+1\) have physical space at most \(r_a+Dy+1/20\) in their units. At most one fits. Its nominal work is at most \(r_a+Dy\), with equality only for the indicated root label and variant in \eqref{eq:residuelb} with \(z'\) in place of \(z\). Indeed, a different colour has a separation greater than \(10D\) even after a possible auxiliary discount. With the root colour there is no discount, and integer equality forces the root level by its fine term and the variant by its sign. We call such an exact terminal's remaining position \emph{filled exactly} if this nominal equality holds.

\subsection{The loss of information between scales}
Let \(E_h\) count the nonexact machines at scale \(h\) plus the number of preceding terminal positions that fail. A position fails if the terminal of scale \(h-1\) is nonexact or if it is exact but its position is not filled exactly. There is no preceding term at \(h=0\). The following estimate controls assignments to earlier machines, even when jobs skip several scales.
\begin{lemma}\label{lem:escape}
For \(k\) sufficiently large,
\[
                 E_0=0,\qquad
                 \frac{E_h}{N_h}\le 100 A B (B/R)^\ell
                       \quad(1\le h\le J).
\]
\end{lemma}
\begin{proof}
For scale \(h\) account for two sets of places. Use the nominal targets \(C_v\) of all scale-\(h\) machines and, for \(h>0\), the remaining positions at exact terminals of scale \(h-1\) with nominal targets \(r_a+Dy\). All targets are in units of scale \(h\).

Their sum is at most the total nominal work of scale-\(h\) jobs. To see the direction of this inequality, the schedule of makespan one fills all \(C_v\)'s and all preceding terminal positions with equality. For any other schedule the sum of the \(r_a\) terms over exact preceding terminals can only decrease by omission of terminals. The number of terms with \(y=1\) cannot increase, because the reference schedule already uses every high auxiliary job at such a terminal. This is the reason for using the same auxiliary type at terminals of both signs. The \(r_a\) terms are positive integers.

All nominal deficits in the two sets of places are nonnegative integers by Lemma~\ref{lem:exactlb} and the preceding position argument. Each nonexact machine and each failed position at an exact preceding terminal contributes at least one unit of deficit. For each omitted position at a nonexact preceding terminal the sum of the targets has decreased by at least one unit as well, since the omitted \(r_a\) is positive and the sum of the \(Dy\) terms has not increased. If \(X_h\) is the nominal work of the jobs of scale \(h\) assigned outside those places, subtraction of the accounted work gives \(E_h\le X_h\). For \(h=0\) there is nowhere else to go, so \(E_0=0\).

For \(h>0\) the only possible destinations outside the two sets are nonexact machines at scale \(h-1\) and machines at scales \(j\le h-2\). At scale \(j\), an exact nonterminal already carries its speed in physical work of that scale. An exact terminal whose position is filled exactly also carries its speed in physical work from scales \(j,j+1\). Indeed the job in the position is a root job with no discount. On either kind of machine the remaining allowance is less than \(1/(20B)\) in units of scale \(j\). For \(2\le t=h-j\le\ell\) even the smallest job of scale \(h\) has work at least \(AB^{-t}\ge1/B\) in those units. Consequently at most \(E_j+E_{j+1}\) machines at scale \(j\) can be destinations for such a job.

Let \(\eta_{h-1}=\max_{0\le j<h} E_j/N_j\). A machine of scale \(j\) accommodates physical work at most \(4AB^{h-j}\) in units of scale \(h\), and nominal work is at most twice physical work. For a distance \(t>\ell\) count all machines of scale \(h-t\), at most \(3R N_{h-t}\). For smaller distances use the bound just proved, using only \(E_{h-1}\) at distance one. Division by \(N_h\), with \(N_{h-t}/N_h=R^{-t}\), gives
\[
\begin{aligned}
 \frac{E_h}{N_h}
 &\le 8A\eta_{h-1}\left(\sum_{t=1}^{\ell}(B/R)^t
                  +\sum_{t=2}^{\ell} B^t/R^{t-1}\right)
              +24A R\sum_{t>\ell}(B/R)^t\\
 &\le (32AB^2/R)\eta_{h-1}+48 A B(B/R)^\ell\\
 &\le \tfrac12\eta_{h-1}+48 A B(B/R)^\ell .
\end{aligned}
\]
Extending sums beyond \(h\) only enlarges the bound. Here \(R\ge64AB^2\) for sufficiently large \(k\), since \(A\) is linear in \(k\) and \(R\ge2^k\). The claimed estimate follows by induction from \(E_0=0\). The last sum allows a job to skip arbitrarily many scales.
\end{proof}

\subsection{Recovering levels from a sum of squares}
The fine parts of three jobs can sum to the required value without agreeing individually with the intended levels. This is the only ambiguity left by Lemma~\ref{lem:exactlb}. We resolve it for almost all machines at once, by counting the \emph{squares} of the fine parts. These squares are used only for the proof.

Call an exact machine \emph{regular} if the multiset of levels of its vertex jobs is the prescribed one. For a terminal machine this is automatic. At level \(k\) the terminal colours and the one nonterminal colour give the roles, and the sum of the fine parts fixes the level \(k\) of the nonterminal job.

\begin{lemma}\label{lem:squares}
At scale \(h\) the number of machines that are not regular, plus the number of failed preceding positions, is at most \(\bigl(1+3(k+1)^2\bigr)E_h\). Every regular nonterminal holds its own label with some variant \(z'\) and its prescribed child labels with variant \(1-z'\).
\end{lemma}
\begin{proof}
Give a job with fine part \(f\) weight \(f^2\). The sum of the weights of all scale-\(h\) jobs is the sum of the prescribed weights over all machines of this scale and all preceding terminal positions. Indeed the schedule of makespan one uses each job once, and variants do not affect the weights. The prescribed weight at a preceding position is \(f_0^2=1\).

At a level \(i<k\), three fine parts on an exact machine must sum to \(3(i+1)+2\). Among integer triples with that sum the sum of squares is uniquely minimized, up to order, by \(i+1,i+2,i+2\). If two entries differ by at least two, moving one unit from the larger to the smaller strictly reduces the sum of squares. Hence every exact machine contributes at least its prescribed weight, with at least one unit more if it is not regular. Every exactly filled preceding position contributes its prescribed weight. The remaining places, counted by \(E_h\), have prescribed weight at most \(3(k+1)^2\) each. Even ignoring all jobs elsewhere, nonnegativity and the total weight identity allow at most \(3(k+1)^2E_h\) extra units. Adding back the \(E_h\) places gives the bound.

For regular machines at levels \(i<k\) the parity colours distinguish the parent from its children, and specify their signs. At level \(k\) the terminal colours make the distinction. For parent variant \(z'\) the signs of the children receiving variant one must sum to \(a(1-z')\). The children sum to \(a\ne0\) and have no nonempty zero-sum subset. Thus all children get variant one when \(z'=0\), and none when \(z'=1\).
\end{proof}

\subsection{Propagation of the variant}
We now count how many terminals still have the variant prescribed by the instance. Say a machine is correct if it is regular and the variant on its own label equals \(z\) in instance \(I_z\). In each level of a scale and for each sign present, consider the fraction of machines that are incorrect. Write \(e_{hi}\) for the largest of these fractions over signs at level \(i\) of scale \(h\). Every nonempty sign class at that level contains at least \(N_h/2\) machines, by replication of the two kinds of root tree. Let \(b_{hi}\) count the machines there that are not regular.

At scale zero all roots are correct, since only their required variants were supplied and \(E_0=0\). At the next level each correct parent has taken the opposite variant of each required child label. Thus, for each child sign, at most the fraction \(e_{hi}\) of its opposite variants can remain for use on child machines. More explicitly, if \(n_a\) denotes the parent count of sign \(a\), and \(m_{ac}\) its multiplicity of children of sign \(c\), the correct parents take at least
\((1-e_{hi})\sum_a n_a m_{ac}\) copies of the opposite variant for sign \(c\). There are exactly \(\sum_a n_a m_{ac}\) such copies. A child which is regular and incorrect requires one of the remaining copies. Hence
\[
                    e_{h,i+1}\le e_{hi}+2b_{h,i+1}/N_h.
\]
At a scale boundary the same counting works for each sign, since there are \(N_h/2\) preceding terminals of that sign. We allow for all failed positions and all new roots that are not regular, even if a failure has already been counted at a preceding terminal. If \(u_h'\) denotes the number of such failed positions then
\[
                 e_{h,0}\le e_{h-1,k+1}+2(u_h'+b_{h,0})/N_h .
\]
The use of fractions separately for each sign avoids multiplying an error by the branching factor. Adding these inequalities over the levels and scales, and using Lemmas~\ref{lem:escape} and~\ref{lem:squares}, yields
\[
 \begin{aligned}
 e_{J,k+1}&\le 2\bigl(1+3(k+1)^2\bigr)\sum_{h=0}^J E_h/N_h\\
            &\le 200\bigl(1+3(k+1)^2\bigr)\added{(J+1)} A B (B/R)^\ell < 1/8
 \end{aligned}
\]
for sufficiently large \(k\), because \(J\le 2^{k\ell/2}\) and \(B/R\le2^{-3k/4}\).

\subsection{From two assignments to an amortized lower bound}
\begin{proof}[Proof of Theorem~\ref{th:lower}]
Take arbitrary near-optimal assignments for \(I_0,I_1\) with error at most \(\eps_k\). More than three quarters of the last terminals are correct in both assignments, by the union bound. On every such machine the terminal variant changes. Its former terminal job survives and must leave this labelled machine, since both assignments have only one terminal job there. Hence the work that changes machines between the two states is at least
\[
                          \tfrac34 N_{J+1} A B^{-J}.
\]
All these jobs are distinct. Permutations among machines of the same speed do not weaken the argument.

Insert \(I_0\) from empty. Repeatedly switch between the two instances, deleting the two initial root jobs and inserting their replacements. Each switch has update work at most \(8A\), and the work moved over its four updates is at least the endpoint distance above. Letting the number of switches tend to infinity removes the initial insertion cost in \eqref{eq:mig}. Thus
\[
               \beta\ge \frac{3}{32}N_{J+1}B^{-J}
                     \ge \frac18 R(R/B)^J .
\]
This holds even with arbitrary information about the future. If desired, multiplying all works and speeds by \(B^J\) gives integral data, since the auxiliary discount and the extra terminal capacity occur only before the last scale. This multiplication does not change any completion time or migration ratio.

Finally choose the largest integer \(k\) satisfying \(100BA\le q=1/\eps\). Since \(B\) is constant and \(A=16\cdot32^{20}(k+2)\), this gives \(k=\Theta(q)\), and \(\eps\le\eps_k\). For all sufficiently large \(q\), the bound on \(\beta\) gives \(\log_2\log_2\beta\ge\lfloor k\ell/2\rfloor-O(1)=\Omega(q\log q)\), as required.
\end{proof}

\begin{corollary}\label{cor:insert}
For a per-update migration budget, the same lower bound \(2^{2^{\Omega(q\log q)}}\) already holds for deterministic online algorithms with insertions only, even when the global maximum job size is given.
\end{corollary}
\begin{proof}
Insert the jobs common to \(I_0,I_1\) first. There are two continuations, each consisting of the two remaining arrivals for its endpoint. Use the same assignment of colours in both instances, giving the largest colour code to \(Z\), so that the largest size occurs in the common prefix. The algorithm has the same assignment at the end of that prefix. Count only the common jobs. The sum of their migrations over the two continuations is at least the distance between the two final assignments, by the triangle inequality for the work of jobs changing machines. The proof of Theorem~\ref{th:lower} bounds this distance below by \(\tfrac34 N_{J+1}AB^{-J}\). The four arrivals together have work at most \(8A\). One of them therefore incurs the stated factor. This argument uses a per-update budget. The common prefix could pay for migration on a single continuation under an amortized budget.
\end{proof}

\section{A per-update guarantee depending on the machine count}\label{sec:step}
A different, shorter argument gives a guarantee on every single update if we allow dependence on \(m\). It uses the grid of Section~\ref{sec:scheme} and the offline EPTAS. It is independent of the window construction.

\begin{theorem}\label{th:step}
For fully dynamic uniform-machine makespan scheduling there is a deterministic \((1+\eps)\)-competitive algorithm with
\[
                        M_t\le 50m b\,v_t\le \frac{1000m}{\eps}\,v_t
                        \qquad\text{for every update }t,
              \qquad b=\lceil 19/\eps\rceil .
\]
The bound is independent of the speed ratio. The running time per update is \(f_1(1/\eps)|I_\tau|^{O(1)}\) for a computable function \(f_1\).
\end{theorem}

\begin{proof}
Only in this section use the smaller grid parameter \(b=\lceil 19/\eps\rceil\). Put \(e=1/b\), \(S=\sum_i s_i\) and \(N=mb\). Use rounded works, and again let \(T\) denote the optimum for them. We first specify the assignment, then analyze its change under an insertion. Reversing the comparison covers deletions.

\paragraph{The jobs scheduled first.}
Read the jobs in nonincreasing order of rounded size. Include job \(r\) in the first set while
\begin{equation}\label{eq:firstset}
                   W_{r-1}\le Np_{(r)},
               \qquad W_{r-1}=\sum_{i<r}p_{(i)} .
\end{equation}
All jobs from the first failure onwards constitute the tail. There are at most \(N+1\) jobs in the first set, because \(W_{r-1}\ge (r-1)p_{(r)}\). The maximum tail size \(p^*\), taken as zero for an empty tail, is at most \(ST/N\), since even the total work is at most \(ST\). Schedule the first set by the deterministic offline EPTAS of~\cite{jansen} at accuracy \(e\), using a fixed order on the multiset. Denote the resulting baseline work on machine \(i\) by \(a_i\).

\paragraph{Divisible tail work.}
For \(x>0\) add \(x\) units of divisible work by raising the lowest completion times together. The common level \(t(x)\) is uniquely determined by
\begin{equation}\label{eq:water}
          F_i^a(x)=(s_i t(x)-a_i)_+,\qquad
                         \sum_i F_i^a(x)=x.
\end{equation}
Set \(t(0)=\min_i a_i/s_i\) and \(F_i^a(0)=0\). Let \(Q\) be the total tail work. At time \((1+e)T\) all baseline times have been reached and the available divisible work is at least \(Q\), by the total work bound. Hence \(t(Q)\le(1+e)T\). The load in time on machine \(i\) after adding its divisible share is \(\max\{a_i/s_i,t(Q)\}\le(1+e)T\).

For \(n_p\) tail jobs of size \(p\), let \(x\) be the work of strictly larger tail jobs. Give machine \(i\) the fractional work
\[
                   V_{ip}=F_i^a(x+n_pp)-F_i^a(x)
\]
of size \(p\). These targets are nonnegative and sum to \(n_pp\).

\paragraph{Making the assignment integral.}
Round separately for each interval \([2^j,2^{j+1})\), writing \(U_j=2^{j+1}\). On each machine order the fractional counts \(V_{ip}/p\) by nonincreasing size. Partition this list into slots of one unit of job count and possibly a last partial slot. Use the matching construction of Section~\ref{sec:roundmix}, here filling the partial slots with fractions of dummy jobs of size zero so as to obtain a perfect matching. The total unused slot count is an integer. In particular every slot wholly occupied by one size receives that size. The count of any one size on a machine differs from its fractional count by at most two, because only its two boundary slots can contribute an error.

On each machine remove the largest real job received in this interval, if one exists. The other jobs have work at most the fractional target in the interval, by the preceding-slot bound. Assign the removed jobs greedily on the machines with \(s_i\ge S/(2m)\), using only the load of these removed jobs of interval \(j\) in the greedy test. This group has speed at least \(S/2\). There are at most \(m\) removed jobs, so the resulting extra time is at most \(4mU_j/S\). The sum of \(U_j\) over nonempty tail intervals is at most \(4p^*\). Thus the extra time is at most \(16m p^*/S\le16eT\). The true makespan is at most
\[
                   (1+17e)(1+e)\OPT
                             \le (1+\eps)\OPT .
\]
The last inequality uses \(18+17/b<19\). All matching and greedy choices in one interval use just its counts and fractional targets, with fixed tie breaking. These choices do not use identities of jobs or any data of smaller intervals.

\paragraph{Sensitivity of the divisible allocation.}
First hold the baseline fixed and insert one tail job of work \(p\). The work intervals of sizes smaller than \(p\) shift to the right by \(p\). Their fractional changes on machine \(i\) are increments of the function \(G_i(x)=F_i^a(x+p)-F_i^a(x)\). Its total variation over \(x\ge0\) is at most \(2p\). Indeed, the right derivative of \(F_i^a\) is zero before \(i\) becomes active and is \(s_i/\sum_{j\in A(x)}s_j\) thereafter, where \(A(x)=\{j:s_jt(x)\ge a_j\}\). Once positive, the derivative can only decrease and is at most one. Its variation is at most two. Write \(G_i(x)\) as the integral of this derivative at \(x+u\) over \(0\le u\le p\), and apply the triangle inequality to the increments on any partition. This proves the claimed bound. The fractional work of size \(p\) itself increases by \(p\) in total. The larger sizes are unchanged. Thus the whole fractional change is at most \((2m+1)p\).

For changes of the first set we compare each fractional table with the proportional allocation for the same tail and zero baseline. We have
\begin{equation}\label{eq:waterchange}
             \sum_{i,p}\left|V_{ip}-\frac{s_i}{S}n_pp\right|
               \le 2\sum_i a_i.
\end{equation}
To verify it, let \([x,y]\) be the interval of work for one size \(p\), so \(y-x=n_pp\). Put
\(d_i=\min\{a_i,s_i t(y)\}-\min\{a_i,s_i t(x)\}\ge0\).
Then \(V_{ip}=s_i(t(y)-t(x))-d_i\). Summing over the machines gives
\[
        V_{ip}-\frac{s_i}{S}(y-x)
                     =\frac{s_i}{S}\sum_j d_j-d_i .
\]
The sum of absolute differences for this size is at most \(2\sum_i d_i\). The \(d_i\)'s telescope over sizes to at most \(a_i\) on machine \(i\), giving \eqref{eq:waterchange}.

\paragraph{What can change at the cutoff.}
Insert a job of rounded work \(p\), last among equals. If it is in the tail, the first set is unchanged and we have the first comparison above. Otherwise the earlier work is at most \(Np\). The former and new first sets each have at most \(N+1\) jobs, and all their jobs from the insertion position onwards have size at most \(p\). Thus the two baseline vectors have combined work \(O(Np)\). Only a suffix of the old first set can be expelled to the tail.

The expelled work is at most \(2p\). Indeed, let \(u\) be the size of the first expelled job, \(v\) the last size in the old first set, and \(W\) the old work preceding that first expelled job. By the new failure, \(W+p>Nu\). By the old last success the old first set has work at most \(Nv+v\). The expelled suffix has work at most \(Nv+v-W<p+v\le2p\). With no expulsions this is automatic. The proportional tables for the two tails then differ by at most \(2p\) in work. Apply \eqref{eq:waterchange} on the two sides. Since the two baselines have combined work \(O(Np)\), the fractional table also changes by only \(O(Np)\). All tail jobs have size at most \(p\) in both states if the first set changes.

\paragraph{From fractional changes to migration.}
Only intervals meeting sizes at most \(p\) can be affected, even if the first set is unchanged. The sum of distinct grid sizes in these intervals is at most \(8bp\). In each state the slot rounding costs at most two count units per machine and size relative to the fractional table. Moving the largest received jobs adds at most \(2mU_j\) in work distance per affected interval, with \(\sum_j U_j\le4p\) over these intervals. Thus rounding adds \(O(mbp)\) to the distance between the tables. The first assignments themselves cost at most \(O(Np)\) when changed. Combining the estimates gives \(O(mb)p\).

Realize the tables by matching common slots of each rounded size on each machine. A specified deletion costs at most one extra equal-size exchange. Reversing the comparison of the two multisets gives the same estimate for a deletion, because the tables depend only on the current multiset and fixed tie breaking. For the numerical constant, the combined first-set work when it changes is at most \((4N+2)p\). The two applications of \eqref{eq:waterchange} and the tail difference therefore cost at most \((8N+6)p\), which also covers a tail-only change. The two roundings add at most \((32mb+16m)p\). Including the first sets and one possible exchange gives at most
\[
             (44N+16m+9)p\le 50N v_t ,
\]
using \(p\le(1+1/b)v_t\), \(b\ge19\), and \(N=mb\). The functions in \eqref{eq:water} are evaluated by sorting the baseline times and linear interpolation. The remaining operations are polynomial apart from the stated offline call.
\end{proof}

\subsection{Tightness when the number of machines is bounded in terms of the accuracy}
A modification of one scale in Section~\ref{sec:lower} shows that the linear dependence on both \(m\) and \(1/\eps\) in Theorem~\ref{th:step} is sometimes necessary. The modification uses signed differences of one or two work units. This lets two jobs of constant work control the variants of jobs of work proportional to \(1/\eps\).

\begin{theorem}\label{th:stepLB}
There is an absolute constant \(c\) such that, for \(m\ge2\) and \(q=1/\eps\ge c\log_2 m\), the best amortized migration factor on \(m\) uniform machines is \(\Theta(mq)\). The same holds for the per-update factor. The lower bound for a per-update factor needs only insertions for deterministic online algorithms. The maximum job size may be given in advance.
\end{theorem}
\begin{proof}
Theorem~\ref{th:step} gives the upper bounds. Set \(A=\lfloor q/8\rfloor\). The two endpoint instances will share all large jobs. Their small job sizes are
\[
                        I_0:\ \{10,15\},\qquad
                        I_1:\ \{11,14\}.
\]
The following two-machine example explains the choice. Use speeds \(A+11,A+15\) and common jobs of sizes \(A,A+1\). With the first pair of small jobs, the first machine must receive \(A+1\) and \(10\). With the second pair it must receive \(A\) and \(11\). Indeed, both instances admit assignments filling both machines at time one, and every assignment of makespan at most \(1+1/q\) must do so, since each capacity increases by less than one and all works are integral. Thus changing the small pair moves both large jobs. This also suffices for any bounded number of machines by adding machines of speed one, on which no job fits.

For the general construction take the two trees, one root of each sign, of a single scale from Section~\ref{sec:lower}, and add two machines called the selector machines. The two root vertices still have their own machines. With depth parameter \(k\ge1\) the total number of machines is
\[
               M_k=2(2^{k+1}-1+R)+2,\qquad
               6\cdot 2^k\le M_k\le 8\cdot2^k.
\]
Use the largest \(k\) with \(M_k\le m\), when it exists. Then \(m<M_{k+1}\le16\cdot2^k\). Give unused machines speed one. When no such \(k\) exists the two-machine example applies.

Use the same colours, signs and fine parts \(f_i=i+1\) for \(i\le k\), \(f_{k+1}=0\). Set \(D=1024(k+2)\). Replace the two works of each vertex and of the auxiliary type by
\[
     p(i,a,z)=A+Dc(i,a)+64 f_i+az,\qquad
     p(Z,y)=A+Dc_Z+y .
\]
Both variants of every vertex, \emph{including the two roots}, are supplied in both instances. Supply one auxiliary job for each terminal, equally divided between its two variants. Choose \(c\) in the theorem large enough that \(A\ge 100\cdot32^{12}D\). This is possible since \(k\le\log_2 m\)\added{; for instance, \(c=2^{82}\) suffices}. All these jobs have size between \(A\) and \(1.01A\).

The speed at a nonterminal vertex is \(p(i,a,0)+\sum_j p(i+1,a_j,1)\) as before. At a terminal of sign \(a\) it is \(2A+D(c(k+1,a)+c_Z)+\max(a,0)\). The two selector machines have speeds
\[
                   p(0,1,1)+10,\qquad p(0,-1,1)+15.
\]
In \(I_z\) use the same assignment on the vertex machines as in the schedule of makespan one in Section~\ref{sec:lower}. Each vertex takes variant \(z\), with the opposite variants of its children or the required auxiliary variant. The additional machines take the unused root variants \(1-z\) of their respective signs. Their remaining spaces are exactly \(10,15\) or \(11,14\), as required.

In either instance any assignment at time at most \(1+1/q\) fills each used machine exactly at time one. To see this, each machine speed is at most \(4A<q\), so no machine can exceed its integral target. Total work equals the sum of these targets on the machines other than the unused speed-one machines. All jobs are too large for those unused machines. The displayed schedule also proves that the optimum is one.

Consider exact equality at a used machine. At most three large jobs fit since each used speed is less than \(4A\). The term \(A\) then forces the intended number of large jobs, since even three deviations of \(0.01A\) and all small jobs together are smaller than \(A\). Subtract these \(A\) terms. The difference in the signed parts has magnitude at most eight, and the difference in small work at most 25. As \(D\) is a multiple of 64, reduction modulo 64 forces the signed parts plus small work to match as integers. The fine parts together contribute less than \(D\) after multiplication by 64. Therefore their sums agree and so do the colour multisets, by the base-32 representation.

On a vertex machine a small job is impossible, since even the smallest has work ten. Each selector machine takes a job of its prescribed root level and sign. Its possible remaining spaces are \(10,11\) for the positive sign and \(15,14\) for the negative sign. Each must receive exactly one small job. The small pair forces the unused root variants to be \(1-z\) on both additional machines.

Finally sum the squared fine parts, as in Lemma~\ref{lem:squares}. The selector machines use exactly their prescribed fine parts. Every vertex machine contributes at least its prescribed sum of squares. Equality of the total therefore forces all vertex machines to be regular. The root vertices have variant \(z\) available. The sign rule and counting at successive levels force all descendants to have variant \(z\) on their own machines. In particular all \(2R\) terminal machines must change their terminal job, forcing work at least \(2RA=\Omega(mq)\) to move.

Repeatedly replacing the small pair costs 50 work per switch. The argument of Theorem~\ref{th:lower} gives the amortized lower bound, and the two continuations from the common prefix as in Corollary~\ref{cor:insert} give the per-update lower bound. In both cases the largest job belongs to the common set.
\end{proof}

\section{A matching guarantee for machine covering}\label{sec:cover}
This section uses the original, unrounded job sizes. It is independent of the makespan construction. We write \(T^*\) for the optimal minimum completion time. If there are fewer than \(m\) jobs, \(T^*=0\). Put the jobs on distinct machines in decreasing order of size and speed. Otherwise let \(p_1\ge\cdots\ge p_m=t>0\) be the \(m\) largest sizes. Assign \(p_i\) to machine \(i\). Write \(Q\) for the total work of all remaining jobs, called the tail. Each tail job has size at most \(t\).

\begin{lemma}\label{lem:deficit}
For a desired minimum time \(x\) put \(d_i(x)=(xs_i-p_i)_+\), let \(D(x)=\sum_i d_i(x)\) and let \(k(x)\) be the number of positive deficits. At \(x=T^*/m\) we have
\begin{equation}\label{eq:coverineq}
               D(x)+(k(x)-1)_+t\ \le\ Q/m .
\end{equation}
\end{lemma}
\begin{proof}
Suppose \(k(x)>0\) and let \(h\) be the first index with a positive deficit. In an optimal solution, at most \(h-1\) machines receive one of the \(h-1\) largest jobs. The remaining machines have total speed at least \(\sum_{i=h}^m s_i\), the sum of the \(m-h+1\) smallest speeds. Therefore
\[
             T^*\sum_{i=h}^m s_i\le Q+\sum_{i=h}^m p_i .
\]
Write \(I=\{i:d_i(x)>0\}\). Then \(I\subseteq\{h,\ldots,m\}\) and \(h\in I\). It follows that
\[
 \begin{aligned}
 mD(x)&=T^*\sum_{i\in I}s_i-m\sum_{i\in I}p_i\\
      &\le Q+(m-h+1)p_h-mp_h-m(k(x)-1)t\\
      &\le Q-m(k(x)-1)t .
 \end{aligned}
\]
The term \((k(x)-1)t\) will pay for crossing the target by one whole job on all but one of the deficient machines.
\end{proof}

\paragraph{Planning for the next updates.}
Maintain the largest \(m\) jobs in sorted order, resolving ties by keeping their previous roles whenever possible. Start an epoch with current \(t,Q\). End it when the sorted top sizes change or the accumulated update work reaches
\[
                      B=\frac1{32}\min\{Q/m,t\}.
\]
In each case use the new instance for the next epoch. If \(Q=0\) the top assignment alone suffices by Lemma~\ref{lem:deficit}, and any change starts a new epoch. During a positive epoch let \(x_0\) be the largest \(x\ge0\) such that
\[
                 D(x)+(k(x)-1)_+t\le (Q+B)/m .
\]
Here \(Q\) and the top sizes refer to the epoch start. This is a one-dimensional computation. Scan the sorted breakpoints \(p_i/s_i\) and solve a linear inequality between consecutive breakpoints. The left side is nondecreasing and left-continuous, including at a simultaneous breakpoint, so the maximum exists. Until the next epoch the current tail work is at most \(Q+B\), and hence \(x_0\ge T^*/m\) by the lemma applied to the current instance.

It suffices to give every machine with positive deficit at \(x_0\) at least \(d_i(x_0)+B\) tail work at the epoch start. Later arrivals can go anywhere and all deletions together remove less than \(B\). For work assignments in the following two cases we use a simple rule. Given nonnegative targets \(z_i\) on \(l\) machines with \(\sum z_i+(l-1)t\le Q\), fill \(l-1\) in order until each first reaches its target. Give the last machine the remainder. Each overshoot costs at most \(t\). If \(l=0\), there is no restriction.

\paragraph{Case 1, \(0<Q<8mt\).}
Use targets \(d_i(x_0)+B\) on the deficient machines. When \(k=k(x_0)\ge1\), the target sum plus the possible overshoots is at most \((Q+B)/m+mB\le Q\), since \(m\ge2\) and \(mB\le Q/32\). Reassigning the whole tail costs at most \(Q\).

\paragraph{Case 2, \(Q\ge8mt\).}
Set \(z_i=\max\{Q/m-3t,d_i(x_0)\}+B\) on every machine. At most one deficit exceeds \(Q/m-3t\), since two would give \(D(x_0)>2Q/m-6t>(Q+B)/m\). Consequently
\[
 \sum_i z_i+(m-1)t
 \le Q-3mt+3t+B/m+mB+(m-1)t\le Q .
\]
Thus all targets can be reached and all machines receive at least \(Q/m-3t\). We also need to preserve old assignments. First remove jobs from each old tail assignment until its remaining work is at most \(z_i\), stopping immediately if it already is. This may undershoot by at most \(t\) on each machine from which work was removed. Use the removed and unassigned jobs to reach the targets with the preceding rule, applied to the residual targets. Their sum plus the same allowance \((m-1)t\) fits since the retained work has been subtracted from both sides.

\paragraph{Amortized cost.}
We give the details to distinguish the expense of a new tail assignment from its total work. Write \(q_i\) for tail loads at an epoch start. In Case 2, \(\sum_i|q_i-Q/m|\le6mt\), since the sum of deficits below the average is at most \(3mt\) and equals the sum of excesses. In Case 1 the distance is at most \(2Q\). Thus in either case it is \(O(\min\{Q,mt\})\).

Let \(V\) be the update work since this start through the change triggering the next epoch, with new values \(\bar Q,\bar t\). On a top change, the entering or departing job has size at least \(t\), and \(\bar t\le V\) as well. Shifting the affected consecutive top positions costs at most \(m\) times the triggering size, since all jobs shifted have size at most that size. The tail gains or loses at most that size. Equal-size identities can be handled by one exchange. In particular \(|Q-\bar Q|\le V\), and the previous tail loads, with departures removed and new tail jobs provisionally placed, differ from the new average vector in \(\ell_1\) by at most \(O(\min\{Q,mt\}+V)\). If the trigger was the budget then \(\min\{Q,mt\}\le32mV\). For a top change the same estimate follows from \(t\le V\). Also
\(\min\{\bar Q,m\bar t\}=O(mV)\), using \(\bar t=t\) for a budget trigger without a top change.

At a Case 1 restart the whole new tail therefore costs \(O(mV)\). At a Case 2 restart the amount removed is at most the preceding distance from the new average, plus \(3m\bar t\) for targets below the average and \(m\bar t\) for undershoots. This too is \(O(mV)\), because \(\bar Q\ge8m\bar t\). The argument covers a transition from or to an empty tail. With fewer than \(m\) jobs, sorted shifts and the transition through \(m\) jobs obey the same top-change bound. Summing over epochs gives \(O(m)\) amortized migration. The algorithm is polynomial and guarantees minimum time at least \(T^*/m\). This proves the matching part of Theorem~\ref{th:cover}.

\section{Scope and further questions}
The construction separates the error in completion time from any fixed upper bound on a job. In the makespan problem an extra job can be placed in spare capacity on sufficiently fast machines. In covering, movement in the opposite direction can be compulsory even when the update has arbitrarily small work, as in Theorem~\ref{th:cover}. As \(m\) varies, this rules out every fixed positive fraction of the optimum under a migration bound independent of the speed ratio.

For makespan, the upper and lower bounds determine \(\log_2\log_2\beta^*(q)\) up to constant factors. The lower bound gives no comparable obstruction to a faster computation of an assignment. The construction also leaves open whether every single makespan update can be served, independently of the number of machines, with migration at most a function of \(\eps\) times that update's work. The covering example uses departures and gives no such obstruction for insertion-only covering.

\paragraph{Status of this draft.}
This research draft was developed and written with ChatGPT. \added{The present version was revised with the assistance of Claude Opus 5.5 (Anthropic), which was used to check the draft, to extend the discussion of related work and the bibliography, and to edit the text.} The proofs have not been independently refereed.

\end{document}